\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[final,expansion=false]{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Algebraically slice knots are 1-solvable},
  pdfauthor={Fereydoun Memarzanjany}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\TL}{\mathrm{TL}}
\newcommand{\SL}{\mathrm{SL}}
\DeclareMathOperator{\lk}{lk}
\DeclareMathOperator{\Arf}{Arf}

\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\inter}{int}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\tr}{tr}

\title{Algebraically slice knots are 1-solvable}
\author{Fereydoun Memarzanjany}
\email{F\_Memarzanjany@outlook.com}
\date{1 January 2027}

\begin{document}
\raggedbottom

\begin{abstract}
We prove that every algebraically slice knot in the three-sphere is smoothly $1$-solvable. Thus $\F_{0.5}=\F_1$ in both the smooth and topological solvable filtrations. Equivalently, an algebraically slice knot is characterized by smooth homology concordance to a knot with a smoothly $0$-solvable derivative in an integral homology three-sphere. Applying Park and Powell's obstruction on all Seifert surfaces gives infinitely many pairwise topologically nonconcordant counterexamples to their solvable Kauffman conjecture at level zero, including one outside $\F_{1.5}$. The algebraic input is a simultaneous integral extension. Every endomorphism $T$ of $V=\Z^g$ extends to an endomorphism $S$ of a finite free lattice $W$ containing $V$ as an abelian direct summand, with $\Lambda^k V\subseteq\operatorname{im}(\Lambda^k S-\Lambda^k(S-I))$ for $k=2,3$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A knot $K$ in $S^3$ is \emph{smoothly slice} (respectively \emph{topologically slice}) if it bounds a smoothly (respectively locally flatly) embedded $2$-disk in the $4$-ball $B^4$. Every slice knot is \emph{algebraically slice} in the sense of Levine \cite[Lemma~2]{Lev69} (see also \cite[Section~2.1]{PP}): on any Seifert surface $F$ of genus $g$, its Seifert pairing vanishes on a rank-$g$ direct summand of $H_1(F;\Z)$. To interpolate between algebraic sliceness and geometric sliceness, Cochran, Orr and Teichner \cite{COT} introduced the \emph{solvable filtration}
\[
  \cdots \subseteq \F_2 \subseteq \F_{1.5} \subseteq \F_1 \subseteq \F_{0.5} \subseteq \F_0
\]
of the knot concordance group, indexed by half-integers $n \in \frac{1}{2}\mathbb{N}_0$. At integer level $n$, zero-framed surgery on the knot must bound a $4$-manifold inducing an isomorphism on first homology, with a geometric hyperbolic basis of surfaces for second homology whose fundamental groups map into the $n$-th derived subgroup. The next half-step strengthens the requirement on one surface in each pair (Section~\ref{sec:solvable}).

At the base, $\F_0$ consists of the knots with vanishing Arf invariant and $\F_{0.5}$ of the algebraically slice knots \cite[Remark~1.3(2)]{COT}. Ray \cite[Proposition~4.7]{Ray21} explains why smooth and locally flat solvability agree for knots. The quotients $\F_n/\F_{n.5}$ have infinite rank for positive integers $n$ \cite[Introduction]{CHL}, \cite[Theorem~4.9]{Ray21}. The other half-steps prompted Ray's Question~4.10 \cite{Ray21}. Otto's separation for string links \cite[Theorem~5.1]{Ott} needs several components. For knots, Davis, Martin, Otto and Park \cite[Theorems~3.2 and~6.6]{DMOP} proved smooth $1$-solvability in genus one for algebraically slice knots and gave sufficient matrix conditions in higher genus. We remove the matrix restrictions by changing the surface and knot within a smooth homology concordance class. Numbering in \cite{DMOP,Ma22} refers to the specified preprints.

Recall that if $F \subset Y$ is a genus-$g$ Seifert surface for a knot $J$ in an integral homology $3$-sphere $Y$, a \emph{derivative} of $J$ on $F$ is an oriented $g$-component link $L \subset \inter(F)$ whose component classes form a basis of a rank-$g$ direct summand of $H_1(F;\Z)$ on which the Seifert form vanishes (Definition~\ref{def:derivative}; for $g = 0$, $L$ is the empty link). For knots in $S^3$ an $n$-solvable derivative implies $(n+1)$-solvability \cite[Theorem~8.9]{COT}. Lemma~\ref{lem:deriv-to-knot} proves the implication needed here over $Y$ at $n=0$. Throughout the statements below, $\F_n^{\mathrm{sm}}$ and $\F_n^{\mathrm{top}}$ denote the smooth and topological solvable filtrations of the smooth and topological concordance groups of knots in $S^3$ (Definition~\ref{def:solvable} and Remark~\ref{rem:cot-compare}).

\begin{theorem}\label{thm:main}
For every oriented knot $K \subset S^3$, the following four conditions are equivalent:
\begin{enumerate}
\item[(a)] $K$ is algebraically slice.
\item[(b)] $K$ is smoothly $1$-solvable.
\item[(c)] $K$ is topologically $1$-solvable, or equivalently topologically $0.5$-solvable in the sense of \cite[Definition~1.2]{COT}.
\item[(d)] $K$ is smoothly homology concordant to an oriented knot $J$ in an oriented integral homology $3$-sphere $Y$ bounding a smooth compact integral homology $4$-ball such that $J$ admits a smoothly $0$-solvable derivative.
\end{enumerate}
In particular, $\F_{0.5}^{\mathrm{sm}} = \F_1^{\mathrm{sm}}$ and $\F_{0.5}^{\mathrm{top}} = \F_1^{\mathrm{top}}$.
\end{theorem}

Does the original knot itself admit a $0$-solvable derivative on some surface in $S^3$? Kauffman's questions on slice knots \cite[p.~226]{Kau87} led to counterexamples on a prescribed surface \cite[Theorem~1.3]{CD15}. Cochran and Davis also discuss a conjecture asking for solvability of a specified associated derivative when the Alexander polynomial is nontrivial \cite[Conjecture~1.4]{CDnull}. Park and Powell allow the choice of both surface and derivative.

\begin{conjecture}[{Park and Powell \cite[Conjecture~6.12]{PP}}]\label{conj:pp}
For every $n \in \frac{1}{2}\mathbb{N}_0$, every $(n+1)$-solvable knot $K \subset S^3$ admits an $n$-solvable derivative on some Seifert surface for $K$.
\end{conjecture}

Davis, Martin, Otto and Park \cite[Corollary~1.1]{DMOP} constructed $1$-solvable knots having no $0$-solvable derivative on a prescribed genus-one surface. This leaves all other surfaces to consider. To obstruct derivatives on \emph{every} Seifert surface simultaneously, Park and Powell \cite[Definition~3.6]{PP} defined a group-homology class $\psi(K,P)$ for each Lagrangian subspace $P$ of the rational Alexander module of $K$. They proved that if $\psi(K,P) \neq 0$ for every rational Lagrangian $P$, then no derivative of $K$ on any Seifert surface can have vanishing Milnor triple linking numbers, and hence no derivative of $K$ is even topologically $0$-solvable \cite[Theorem~4.4, Definition~6.13 and Proposition~6.14(2)]{PP}; moreover, they constructed an infinite family $\mathcal{S}$ of algebraically slice knots with this property spanning infinitely many concordance classes \cite[Theorem~C and Proposition~6.14(1),(4)]{PP}. The authors explicitly left $1$-solvability of their Example~6.4 undecided. Already in a June 2016 lecture abstract on joint work with Powell, Park \cite{Pa16} observed that an equality $\F_{0.5} = \F_1$ would immediately refute the $n$-solvable Kauffman conjecture at $n = 0$. Combining Theorem~\ref{thm:main} with Park and Powell's all-surfaces obstruction yields that refutation.

\begin{corollary}\label{cor:conj}
Conjecture~\ref{conj:pp} fails at $n=0$ in both categories. There exist infinitely many pairwise topologically (hence smoothly) nonconcordant knots in $S^3$ that are smoothly $1$-solvable but have no topologically $0$-solvable derivative on any Seifert surface. At least one such knot is outside $\F_{1.5}^{\mathrm{top}}$.
\end{corollary}

In Section~\ref{sec:example} we also give a short second proof that the explicit genus-three knot $K_{(3,5,17)}$ of \cite[Example~6.4]{PP} is smoothly $1$-solvable (Proposition~\ref{prop:explicit}). That direct argument requires neither the general polynomial divisibility machinery of Section~\ref{sec:lattice} nor a second batch of bands: it combines a single three-band surface enlargement with an explicit $6 \times 6$ integral matrix calculation and the method of \cite[Theorem~6.6]{DMOP} with Proposition~\ref{prop:zero}.

\subsection*{Scope and limitations}
We obtain $1$-solutions. This does not establish sliceness or resolve the slice--ribbon conjecture. Indeed, for $K\in\mathcal S$ no $1$-solution has $\pi_1(M_K)\to\pi_1(W)$ surjective, so $K$ cannot be homotopy ribbon \cite[Theorem~C and Proposition~6.14(3)]{PP}. Even the map on integral Alexander modules modulo integer torsion fails to be onto (Remark~\ref{rem:consistency}). The obstruction concerns the particular representative in $S^3$. We assert no higher-level analogue.

\subsection*{Outline of the proof}
Let $L$ be a derivative on a genus-$g$ Seifert surface $F$ of an algebraically slice knot $K \subset S^3$. By Proposition~\ref{prop:zero} (the sufficient direction of Martin's criterion \cite[Corollary~4.2]{Ma22} over homology spheres bounding smooth homology balls), a zero-linking link in such a homology sphere is smoothly $0$-solvable once its Milnor triple linking numbers $\TL(L) \in \Lambda^3 \Z^g$, its mod-$2$ Sato--Levine invariants $\SL(L) \in \Lambda^2(\Z/2)^g$, and its component Arf invariants vanish. Following Davis, Martin, Otto and Park \cite{DMOP}, paired infections along positive and negative push-offs of wedges of dual curves on $F$ preserve the smooth homology concordance class while shifting $\TL(L)$ by the image of $D_3(T) = \Lambda^3 T - \Lambda^3(T - I)$ and $\SL(L)$ by the image of $D_2(T) = \Lambda^2 T - \Lambda^2(T - I) \bmod 2$, where $T$ is the off-diagonal linking matrix of $L$ with the dual curves (Proposition~\ref{prop:infect}). On a fixed surface these operators need not be surjective: for $T = \diag(3,5,17)$, $D_3(T)$ acts on $\Lambda^3 \Z^3 \cong \Z$ as multiplication by $3\cdot 5\cdot 17 - 2\cdot 4\cdot 16 = 127$.

To overcome this obstruction, we prove an unconditional theorem on integral matrices (Theorem~\ref{thm:lattice}, deduced from the uniform monic divisibility Lemma~\ref{lem:divide}): every endomorphism $T$ of $V = \Z^g$ extends to a finite free lattice $W \supseteq V$ with $V$ an abelian direct summand and endomorphism $S$ such that $\Lambda^k V \subseteq D_k(S)(\Lambda^k W)$ for $k = 2, 3$. Geometrically, puncturing $F$ in a boundary collar and attaching fusion bands produces a smooth ribbon concordance from $K$ to a knot $K' \subset S^3$ whose enlarged derivative adds split disk-bounding components and realizes any upper block-triangular matrix $\left(\begin{smallmatrix} T & C \\ 0 & B \end{smallmatrix}\right)$ (Proposition~\ref{prop:bands}). Because killing $\TL$ can alter Sato--Levine invariants on the first batch of added components, we apply Theorem~\ref{thm:lattice} \emph{twice} ($V \subseteq W_1 \subseteq W_2$, Corollary~\ref{cor:two-step}) and attach two batches of bands in $S^3$ before performing any infections (Lemma~\ref{lem:two-batches}). The triple-linking infections use only wedges from $W_1$ that miss the disks bounded by the second-batch components, forcing the post-infection $\SL$ error to remain supported in $\Lambda^2(W_1 \otimes \Z/2)$, which lies in the image of $D_2(S_2) \bmod 2$.

\subsection*{Conventions}
Unless explicitly labeled \emph{topological}, all manifolds and embeddings are smooth ($C^\infty$), compact and oriented. We take the interval direction first in oriented cobordism products. Boundaries are oriented by the outward-normal-first convention, so $\partial(M \times [0,1]) = (M \times \{1\}) \sqcup (-M \times \{0\})$. All homology spheres and homology balls are integral ($H_*(-;\Z) \cong H_*(S^3;\Z)$ or $H_*(B^4;\Z)$), and homology groups have $\Z$ coefficients when omitted.

\section{Methodology}\label{sec:methodology}

\subsection*{Research and writing}
Fereydoun Memarzanjany directed the research, selected the questions and coordinated the verification and scope checks. The project records attribute the proof search for Theorem~\ref{thm:main}, the integral extension, band construction, spin criterion and rank-six example to OpenAI GPT-6.3 (including GPT-6.3 Astra at maximum reasoning effort) and Anthropic Claude Opus 5.6. Astra developed the tensor and lattice arguments, two-stage construction and computational witnesses. Opus contributed earlier mathematical exposition. Separate Opus and Astra sessions reviewed earlier arguments for the homology-sphere step, the definition of a derivative and the handle trace.

Google Gemini 4 Carbon (high reasoning effort) drafted the consolidated text, checked sources, prepared the figures and wrote Python checks of the finite computations. A new GPT-6.3 Astra session (Codex, maximum reasoning effort) reviewed that draft, checked primary sources and arithmetic independently, and prepared this revision, including the protected subsurface argument, the spin filling by doubling, and the Alexander module calculations. Its review concerned the preceding text. No human referee approval is claimed.

\subsection*{Algebraic verification and access}
Astra used Lean~4.37.1 and Mathlib~v4.37.1. An archived comparison with Lean, con-ron and NanoDa covers four targets in \texttt{TensorExtension}. They are \texttt{uniform\_divisor} (Lemma~\ref{lem:divide}), \texttt{lattice\_extension} (a tensor version of Theorem~\ref{thm:lattice} using the coinduced lattice $\Hom_{\Z}(\Z[s]/(pq),V)$), \texttt{quadratic\_block} (the matrix identity in Remark~\ref{rem:quadratic-block}) and \texttt{rank\_six} (minor equations and a binary inverse in Proposition~\ref{prop:explicit}). The printed quotient construction can have a different rank.

Three module-private results were checked separately by Lean. In \texttt{TensorExtension}, the declaration \texttt{successive\_exterior} concerns the two successive integral lifts in Corollary~\ref{cor:two-step}. In \texttt{DiagonalExample}, the declarations \texttt{realized} and \texttt{all\_choices} concern coordinate planes and arithmetic nondivisibility in Lemma~\ref{lem:lagrangians}. These checks do not cover the adapted bases, reduction step, Alexander module interpretation, exact group-homology orders, external theorems, or geometric arguments. The headline results rely on those arguments. The proof files, logs and scripts are private. No external dataset is needed. Section~\ref{sec:example} gives the matrices, computations and derivations independently of those files.

\section{Solvability, derivatives and paired string-link infection}\label{sec:solvable}

We use the geometric formulation of \cite[Definition~1.9]{DMOP}, \cite[Definition~2.5]{PP} and \cite[Definition~4.5]{Ray21}. Only the levels $0$, $0.5$ and $1$ enter the construction.

\begin{definition}[Zero-surgery, $n$-solutions and homology concordance]\label{def:solvable}
Let $Y$ be an oriented integral homology $3$-sphere and $L = L_1 \cup \dots \cup L_m \subset Y$ ($m \ge 0$) an oriented link whose pairwise linking numbers $\lk_Y(L_i,L_j)$ ($i \neq j$) vanish. Let $M_L$ denote the closed oriented $3$-manifold obtained by $0$-framed Dehn surgery on every component of $L$ (for the empty link $m = 0$, $M_{\emptyset} = Y$). For $n \in \mathbb{N}_0$, a \emph{smooth} (respectively \emph{topological}) \emph{$n$-solution} for $L$ is a compact, connected, oriented smooth (respectively topological) $4$-manifold $W$ with oriented boundary $\partial W = M_L$ such that:
\begin{enumerate}
\item[(1)] the boundary inclusion induces an isomorphism $i_* \colon H_1(M_L;\Z) \xrightarrow{\sim} H_1(W;\Z) \cong \Z^m$;
\item[(2)] $H_2(W;\Z)$ is free of even rank $2k$ ($k \ge 0$) and has a basis $\{[A_1],\dots,[A_k],\allowbreak [D_1],\dots,[D_k]\}$ represented by closed, connected, oriented surfaces $A_1,\dots,A_k$, $D_1,\dots,D_k$ smoothly (respectively locally flatly) embedded in $\inter(W)$ with trivial normal bundles, pairwise disjoint except that for each $r \in \{1,\dots,k\}$, $A_r$ and $D_r$ intersect transversely in a single point with sign $+1$;
\item[(3)] the images of $\pi_1(A_r)$ and $\pi_1(D_r)$ lie in $\pi^{(n)}$ for every $r$, where $\pi=\pi_1(W)$, $\pi^{(0)}=\pi$ and $\pi^{(j+1)}=[\pi^{(j)},\pi^{(j)}]$. Normality makes this independent of basepoint paths.
\end{enumerate}
An $(n.5)$-solution additionally requires the image of each $\pi_1(A_r)$ to lie in $\pi^{(n+1)}$. For any such level a link is solvable at that level if it admits the corresponding solution. For knots in $S^3$ write $\F_n^{\mathrm{sm}}$ and $\F_n^{\mathrm{top}}$ for the resulting subgroups of the respective concordance groups.

Two oriented knots $J \subset Y$ and $J' \subset Y'$ in integral homology $3$-spheres are \emph{smoothly} (respectively \emph{topologically}) \emph{homology concordant} if there exist a compact, connected, oriented smooth (respectively topological) $4$-manifold $X$ with $\partial X = Y' \sqcup (-Y)$ whose boundary inclusions $Y \hookrightarrow X$ and $Y' \hookrightarrow X$ induce isomorphisms on $H_*(-;\Z)$, together with a smoothly (respectively locally flatly) properly embedded oriented annulus $C \cong S^1 \times [0,1] \subset X$ with $\partial C = J' \sqcup (-J)$.
\end{definition}

\begin{remark}[Comparison with the spin equivariant definition of \cite{COT}]\label{rem:cot-compare}
For knots, compare \cite[Definition~1.2, Theorem~8.4 and Definition~8.5]{COT}. Freeness of $H_1(W;\Z)$ gives $H^2(W;\Z/2)\cong\Hom(H_2(W;\Z),\Z/2)$. Each framed oriented basis surface evaluates $w_2(W)$ to its even Euler characteristic modulo two. Thus $W$ is spin. In a geometric $1$-solution both halves of the basis lift to the universal abelian cover. Distinct translates of each lift are disjoint. After choosing paired lifts meeting above the unique intersection, the equivariant intersections are hyperbolic and the framed embedded surfaces have zero self-intersection. In particular the first half is a $1$-Lagrangian with $1$-duals. At $0.5$ only the first half must lift, with ordinary $0$-duals given by the second half. Thus both give $0.5$-solutions in the equivariant sense, which for knots in $S^3$ implies algebraic sliceness \cite[Remark~1.3(2),(3)]{COT}. This direction suffices.
\end{remark}

\begin{lemma}[Invariance under homology concordance]\label{lem:hom-conc}
Let $n \in \{0, 1\}$. If two oriented knots $J \subset Y$ and $J' \subset Y'$ in integral homology $3$-spheres are smoothly (respectively topologically) homology concordant, then $J$ is smoothly (respectively topologically) $n$-solvable if and only if $J'$ is.
\end{lemma}

\begin{proof}
Let $(X,C)$ be a homology concordance from $J \subset Y$ to $J' \subset Y'$ with tubular neighborhood $\nu(C) \cong S^1 \times [0,1] \times D^2$ trivialized so as to induce the $0$-framing on $J \subset Y$. Comparing the Mayer--Vietoris sequences of $Y = (Y \setminus \inter\nu(J)) \cup \nu(J)$ and $X = (X \setminus \inter\nu(C)) \cup \nu(C)$ via the Five Lemma shows that $Y \setminus \inter\nu(J) \hookrightarrow X \setminus \inter\nu(C)$ and $Y' \setminus \inter\nu(J') \hookrightarrow X \setminus \inter\nu(C)$ induce isomorphisms on integral homology. Hence the push-off of $C$ along the chosen trivialization restricts at $Y'$ to the unique nullhomologous longitude in $Y' \setminus \inter\nu(J')$, namely the $0$-framing of $J'$. Gluing $D^2 \times S^1 \times [0,1]$ to $X \setminus \inter\nu(C)$ along $S^1 \times S^1 \times [0,1]$ therefore builds a compact oriented $4$-manifold $Z$ with $\partial Z = M_{J'} \sqcup (-M_J)$ whose boundary inclusions $M_J \hookrightarrow Z$ and $M_{J'} \hookrightarrow Z$ induce isomorphisms on $H_*(-;\Z)$.

Given an $n$-solution $W'$ for $J'$ ($\partial W' = M_{J'}$), form $W = (-Z) \cup_{M_{J'}} W'$, which has oriented boundary $\partial W = M_J$. In the Mayer--Vietoris sequence of $W$, the isomorphism $H_*(M_{J'}) \xrightarrow{\sim} H_*(-Z)$ yields $H_1(M_J) \xrightarrow{\sim} H_1(-Z) \xrightarrow{\sim} H_1(W)$ and shows that the inclusion $W' \hookrightarrow W$ induces an isomorphism $H_2(W';\Z) \xrightarrow{\sim} H_2(W;\Z)$. The embedded surfaces $A_r, D_r \subset \inter(W') \subset \inter(W)$ retain trivial normal bundles and pairwise intersections, and for $n = 1$ functoriality of commutator subgroups maps $\pi_1(W')^{(1)}$ into $\pi_1(W)^{(1)}$. Thus $W$ is an $n$-solution for $J$. The converse is symmetric.
\end{proof}

\begin{definition}[Derivatives, dual curves, linking matrices and link invariants]\label{def:derivative}
Let $J \subset Y$ be an oriented knot in an oriented integral homology $3$-sphere $Y$, and let $F \subset Y$ be a Seifert surface for $J$ (a compact, connected, oriented surface with $\partial F = J$) of genus $g \ge 0$. Let $\theta_F \colon H_1(F;\Z) \times H_1(F;\Z) \to \Z$, $\theta_F([u],[v]) = \lk_Y(u, v^+)$, be the Seifert pairing, where $v^+$ is pushed off $F$ in the positive normal direction $\vec{n}_F$ (chosen so that $(T_p u, T_p v, \vec{n}_F)$ is positively oriented in $TY$ whenever $u \cdot_F v = +1$).
\begin{enumerate}
\item[(1)] The knot $J$ is \emph{algebraically slice} if for some (equivalently every) Seifert surface $F$ of genus $g$, $H_1(F;\Z) \cong \Z^{2g}$ contains a rank-$g$ direct summand (\emph{metabolizer}) on which $\theta_F$ vanishes identically.
\item[(2)] A \emph{derivative} of $J$ on $F$ is an oriented $g$-component link $L = L_1 \cup \dots \cup L_g \subset \inter(F)$ of pairwise disjoint simple closed curves whose homology classes $[L_1],\dots,[L_g]$ form a \emph{basis of a rank-$g$ direct summand} of $H_1(F;\Z)$ on which $\theta_F$ vanishes (for $g = 0$, $L = \emptyset$). In particular, $\lk_Y(L_i, L_j) = 0$ for all $i \neq j$ and the surface framing of each $L_i$ along $F$ coincides with its $0$-framing in $Y$.
\item[(3)] Suppose $g \ge 1$. Cutting $F$ along a tubular neighborhood $\nu_F(L)$ produces a connected planar surface $F \setminus \inter\nu_F(L)$ with $2g + 1$ boundary circles: if $F \setminus \inter\nu_F(L)$ were disconnected, a connected component $F_1$ disjoint from $\partial F = J$ could not contain both boundary copies of every $L_i$ touching $\partial F_1$ (as $F$ has no closed component), yielding a nontrivial relation $0 = [\partial F_1] = \sum_{i=1}^g \varepsilon_i [L_i]$ ($\varepsilon_i \in \{-1,0,1\}$) in $H_1(F;\Z)$ contradicting linear independence of $[L_1],\dots,[L_g]$; Euler characteristic $\chi(F \setminus \inter\nu_F(L)) = 1 - 2g$ then forces genus zero. Joining the two boundary copies of each $L_j$ by $g$ pairwise disjoint arcs in $F \setminus \inter\nu_F(L)$ gives pairwise disjoint oriented simple closed curves $\alpha_1,\dots,\alpha_g \subset \inter(F)$, called \emph{dual curves} to $L$, oriented so that $L_i \cdot_F \alpha_j = \delta_{ij}$. Under the orientation convention above, pushing $\alpha_j$ off $F$ in directions $\pm \vec{n}_F$ to $\alpha_j^\pm$ satisfies $\lk_Y(L_i,\alpha_j^-) - \lk_Y(L_i,\alpha_j^+) = L_i \cdot_F \alpha_j = \delta_{ij}$. We define the \emph{linking matrix} $T \in M_g(\Z)$ of $(F,L,\alpha)$ by
\[
  T = \bigl(\lk_Y(L_i,\alpha_j^-)\bigr)_{1 \le i,j \le g}, \qquad\text{so that}\qquad \bigl(\lk_Y(L_i,\alpha_j^+)\bigr)_{1 \le i,j \le g} = T - I_g,
\]
and identify $T$ with the endomorphism $e_j \mapsto \sum_{i=1}^g T_{ij} e_i$ of $\Z^g$ in its standard basis $e_1,\dots,e_g$.
\item[(4)] For any endomorphism $S$ of an abelian group $M$ and $k \ge 1$, set
\[
  D_k(S) = \Lambda^k S - \Lambda^k(S - \id_M) \colon \Lambda^k M \longrightarrow \Lambda^k M.
\]
\item[(5)] For an oriented $g$-component link $L \subset Y$ ($g \ge 0$) with vanishing pairwise linking numbers, nullhomology in the complement of the other components guarantees that each component $L_i$ bounds a compact, connected, oriented Seifert surface $G_i \subset Y$ disjoint from $\bigcup_{j \neq i} L_j$, with $G_1,\dots,G_g$ mutually transverse \cite{Coc90}. Then Milnor's triple linking numbers $\bar{\mu}_L(ijk) \in \Z$ ($1 \le i < j < k \le g$) and the mod-$2$ Sato--Levine invariants $\bar{\mu}_L(iijj) \in \Z/2$ ($1 \le i < j \le g$) \cite{Sat84,Coc90,DMOP} can be defined by the following surface formulas (fix a uniform sign convention). Up to that sign, $\bar{\mu}_L(ijk)$ counts the signed triple intersection points $G_i \cap G_j \cap G_k$, and $\bar{\mu}_L(iijj) \equiv \sum_{u,v} \lk_Y(a_u, a_v^+) \pmod{2}$ where $G_i \cap G_j = \bigcup_u a_u$ and $a_v^+$ is pushed off along $\vec{n}_{G_i}$. The component Arf invariant uses the quadratic form $[a]\mapsto\lk_Y(a,a^+)\bmod 2$ on $H_1(G_i;\Z/2)$. These definitions also work in $Y$. Indeed, cap the $G_i$ in zero surgery and use the spin structure extending from $Y$ across the even surgery trace. Each capped surface represents the dual of a specified meridian coordinate. The resulting map to the torus is fixed up to homotopy, so its framed fibers have well-defined spin bordism classes. The fiber computations in Section~\ref{sec:zero} identify these with the displayed counts and Arf invariants. For this observation the trace starts at $Y$ with its unique spin structure, which extends over the zero-framed handles since the framings come from Seifert surfaces. We write
\[
  \TL(L) = \sum_{1 \le i < j < k \le g} \bar{\mu}_L(ijk)\, e_i \wedge e_j \wedge e_k \in \Lambda^3 \Z^g, \qquad
  \SL(L) = \sum_{1 \le i < j \le g} \bar{\mu}_L(iijj)\, \bar{e}_i \wedge \bar{e}_j \in \Lambda^2(\Z/2)^g.
\]
\end{enumerate}
\end{definition}

Note that every algebraically slice knot $K \subset S^3$ admits a derivative on every Seifert surface $F$ of genus $g$: a rank-$g$ direct summand on which $\theta_F$ vanishes is isotropic for the unimodular symplectic intersection form $\theta_F^\mathsf{T} - \theta_F$ on $H_1(F;\Z)$, hence extends to a symplectic basis of $H_1(F;\Z)$, which is realized geometrically by a system of curves on the one-boundary surface $F$ because the mapping class group of $F$ acts transitively on symplectic bases (compare \cite[Sections~2.1 and 2.3]{PP}).

\begin{proposition}[{Paired wedge infections; after Davis, Martin, Otto and Park \cite{DMOP}}]\label{prop:infect}
Let $J \subset Y$ be an oriented knot in an integral homology $3$-sphere with a Seifert surface $F$ of genus $g \ge 1$, a derivative $L$, dual curves $\alpha = (\alpha_1,\dots,\alpha_g)$, and linking matrix $T$.
\begin{enumerate}
\item[(i)] For every triple $1 \le i < j < k \le g$ and every $m \in \Z$, there exists an oriented knot $J' \subset Y'$ smoothly homology concordant to $J$, with a Seifert surface $F'$, derivative $L'$ and dual curves $\alpha'$ having the same matrix $T$, such that
\[
  \TL(L') = \TL(L) + m\, D_3(T)(e_i \wedge e_j \wedge e_k).
\]
\item[(ii)] For every pair $1 \le i < j \le g$, there exists such a smoothly homology-concordant knot $J' \subset Y'$ with the same matrix $T$ such that
\[
  \TL(L') = \TL(L) \qquad\text{and}\qquad \SL(L') = \SL(L) + D_2(T)(\bar{e}_i \wedge \bar{e}_j).
\]
\item[(iii)] There exists such a smoothly homology-concordant knot $J' \subset Y'$ with the same matrix $T$ such that $\TL(L') = \TL(L)$, $\SL(L') = \SL(L)$, and $\Arf(L'_r) = 0$ for all $1 \le r \le g$.
\end{enumerate}
Moreover, in \textup{(i)} and \textup{(ii)}, $(Y',F',L',\alpha')$ agrees with $(Y,F,L,\alpha)$ outside tubular neighborhoods of the two push-offs $W_\alpha^+, W_\alpha^-$ in $Y \setminus F$ of an embedded wedge of circles $W_\alpha \subset \inter(F)$ with planar neighborhood and oriented petals homologous on $F$ to $\alpha_i,\alpha_j,\alpha_k$ (respectively $\alpha_i,\alpha_j$).
\end{proposition}

\begin{proof}
This is established in \cite[Propositions~2.3, 3.1, 4.3, 6.3 and 6.5, and Remark~6.2]{DMOP}; we recall the argument to confirm that it applies uniformly in integral homology spheres and confines the modification as stated. For $k\in\{1,2,3\}$ cut along the selected dual curves. Their complementary surface is connected by independence and the boundary-relation argument of Definition~\ref{def:derivative}. From a small interior disk run disjoint strips to one chosen side of each cut curve, successively joining distinct boundary circles. Thicken the disk, strips and annuli about the curves to a planar subsurface $N$ with $k$ holes. Take a bouquet spine $W_\alpha$ whose oriented petals follow the strips around the holes. Their classes agree with the selected dual classes. Use disjoint boundary parallels of the holes for the surface longitudes. Fix a bicollar $N \times [-\varepsilon,\varepsilon] \subset Y \setminus \nu(J)$ of $N$, and set $H_\pm = N \times [\pm\varepsilon/2 - \delta, \pm\varepsilon/2 + \delta]$ ($0 < \delta < \varepsilon/4$), which are disjoint genus-$k$ handlebodies in $Y \setminus F$ thickening the push-offs $W_\alpha^\pm$. Let $S \subset D^2 \times [0,1]$ be a pure $k$-component string link with vanishing pairwise linking numbers and exterior $E(S) = (D^2 \times [0,1]) \setminus \inter\nu(S)$, and let $-S$ be its concordance inverse. Removing $\inter(H_+) \sqcup \inter(H_-)$ from $Y$ and gluing in $E(S)$ and $E(-S)$ so that the meridians of each handlebody match the $0$-framed longitudes of the string link and the surface-framed longitudes of $W_\alpha^\pm$ match the meridians of the string link produces a closed oriented $3$-manifold $Y'$ containing the untouched surface $F$ and curves $J, L, \alpha$.

To see that $Y'$ is an integral homology $3$-sphere and $J' = J \subset Y'$ is smoothly homology concordant to $J \subset Y$, take a thin U-shaped strip $U \cong [-\delta,\delta] \times [0,1] \subset [-\varepsilon,\varepsilon] \times [0,1]$ meeting $[-\varepsilon,\varepsilon] \times \{1\}$ in $[-\varepsilon/2-\delta,-\varepsilon/2+\delta] \times \{1\}$ and $[\varepsilon/2-\delta,\varepsilon/2+\delta] \times \{1\}$ and disjoint from $[-\varepsilon,\varepsilon] \times \{0\}$. Then $P = N \times U \subset (Y \setminus \nu(J)) \times [0,1]$ is diffeomorphic to $H_+ \times [0,1]$ and meets $\partial(Y \times [0,1])$ solely along $H_- \sqcup H_+ \subset Y \times \{1\}$ (with opposite end orientations). Crucially, this product embedding exists because both push-offs come from a single wedge $W_\alpha$ on $F$ (avoiding the general boundary-link issue noted in \cite[Remark~1.6]{PP}). Set $Z_0 = (Y \times [0,1]) \setminus \inter(P)$ and $Z = Z_0 \cup_{(\partial H_+)\times[0,1]} (E(S) \times [0,1])$. The strip fixes the planar longitudes and reverses transverse meridians between ends, as required by \cite[Definition~4.2]{DMOP}. Thus the two ends of the inserted product give $E(S)$ and its reflection with reversed strand orientations, $E(-S)$.

Write $Y_0=Y\times\{0\}$. In the relative Mayer--Vietoris sequence of $(Y\times[0,1],Y_0)$ the maps
\[
 H_i(\partial H_+\times[0,1])\longrightarrow H_i(Z_0,Y_0)\oplus H_i(P)
\]
are isomorphisms in every degree since the relative homology vanishes. The same holds after replacing $P$ by the exterior product. Indeed, the exterior has the homology of a handlebody (cut out the strand neighborhoods and use Mayer--Vietoris). The surface longitudes map to its meridian basis, while handlebody meridians map to zero because the zero-framed string longitudes have all linking numbers zero. This identifies the second components of the maps in degree one, the only positive degree with nonzero target in that summand. Connectedness handles degree zero. Thus $H_*(Z,Y_0)=0$, and duality gives $H_*(Z,Y')=0$. The annulus $J\times[0,1]$ survives in $Z_0$, so we have a smooth homology concordance.

Because $S$ has vanishing pairwise linking numbers, any bounding $2$-chain in $Y$ meeting $H_\pm$ in meridional disks can be completed in $E(\pm S)$ by string-link Seifert surfaces, so all pairwise linking numbers in $Y \setminus (H_+ \cup H_-)$---in particular $\lk(L_r,L_s)$ and the matrix $T$---are unchanged in $Y'$. Choose the push-offs used to read the new matrix in a thinner collar of $F$. The calculations of \cite[Corollary~5.4 and Section~6]{DMOP} apply here. They cut out disks at intersections with the petals, insert parallel surfaces for the string longitudes and resolve self-intersections locally. The signed disk counts are the linking columns, and the old intersection curves outside the handlebodies retain their linking numbers. These operations use Seifert surfaces and integral linking in a homology sphere. For the triple determinant formula see also \cite[Lemma~3.1]{Pa17}. For $k = 3$ and $W_\alpha$ formed from $\alpha_i,\alpha_j,\alpha_k$, \cite[Proposition~6.5]{DMOP} shows that infection along a single handlebody with linking matrix $C$ changes $\TL$ by $\pm\bar{\mu}_{\widehat{S}}(123)\,\Lambda^3 C(e_1 \wedge e_2 \wedge e_3)$, where $\widehat{S}$ is the closure of $S$. Since $W_\alpha^-$ and $W_\alpha^+$ have linking columns from $T$ and $T - I_g$ and $\bar{\mu}_{\widehat{-S}}(123) = -\bar{\mu}_{\widehat{S}}(123)$, the net change in $\TL(L)$ is $\pm\bar{\mu}_{\widehat{S}}(123)\, D_3(T)(e_i \wedge e_j \wedge e_k)$. Every integer occurs as $\bar{\mu}_{\widehat{S}}(123)$ for an appropriate iterated Borromean string link $S$, giving~(i). For $k = 2$ and $W_\alpha$ formed from $\alpha_i,\alpha_j$, \cite[Proposition~6.3 and Remark~6.2]{DMOP} show that paired infection changes $\SL(L)$ by $\bar{\mu}_{\widehat{S}}(1122)\, D_2(T)(\bar{e}_i \wedge \bar{e}_j) \bmod 2$ while leaving $\TL(L)$ unchanged; choosing $S$ whose closure is the Whitehead link ($\bar{\mu}_{\widehat{S}}(1122) = \pm 1$) gives~(ii).

Finally, for~(iii), fix an index $i \in \{1,\dots,g\}$ with $\Arf(L_i) = 1$ and perform paired $k = 1$ infection along $\alpha_i^+$ and $\alpha_i^-$ using a knot $K_0 \subset S^3$ with $\Arf(K_0) = 1$ (such as the trefoil) and $-K_0$. Choose pairwise boundary-disjoint Seifert surfaces $G_1,\dots,G_g \subset Y$ meeting $\nu(\alpha_i^\pm)$ in parallel meridional disks. Replacing each meridional disk of $\nu(\alpha_i^\pm)$ in $G_r$ by a parallel copy of a Seifert surface for $\pm K_0$ creates no new pairwise or triple intersections among distinct surfaces $G_r'$, leaving $\TL(L)$ and $\SL(L)$ unchanged, and adds one copy of the knot's Seifert quadratic form per disk to the component form. Indeed the old symplectic curves avoid the disks, while basis curves in a new piece have zero linking with exterior curves since they vanish in the first homology of the knot exterior. Cross terms between copies also vanish in the mod-two quadratic form by disjointness on the surface. Counting disks modulo two thus changes $\Arf(L_r)$ by
\[
  \bigl(\lk_Y(L_r,\alpha_i^+)^2 + \lk_Y(L_r,\alpha_i^-)^2\bigr)\Arf(K_0) \equiv \lk_Y(L_r,\alpha_i^-) - \lk_Y(L_r,\alpha_i^+) = \delta_{ri} \pmod{2}.
\]
Repeating for each $i$ with $\Arf(L_i) = 1$ clears all component Arf invariants without altering $\TL$ or $\SL$.
\end{proof}

\section{Uniform polynomial divisibility and integral lattice extensions}\label{sec:lattice}

In this section we prove the purely algebraic core of the paper. Throughout, tensor and exterior powers of abelian groups are taken over $\Z$ unless marked otherwise.

\begin{theorem}\label{thm:lattice}
Let $g \ge 0$ be an integer and $T$ an endomorphism of $V = \Z^g$. There exist a free abelian group $W$ of finite rank, an injective homomorphism $\iota \colon V \to W$ such that $W / \iota(V)$ is free, and an endomorphism $S$ of $W$ satisfying $S \circ \iota = \iota \circ T$ such that
\[
  (\Lambda^k \iota)(\Lambda^k V) \subseteq D_k(S)(\Lambda^k W) \qquad\text{for } k = 2 \text{ and } k = 3.
\]
\end{theorem}

Theorem~\ref{thm:lattice} follows from a ring-theoretic divisibility lemma that works uniformly across all commutative rings, including rings with nilpotents and zero divisors.

\begin{lemma}\label{lem:divide}
Let $p \in \Z[s]$ be any monic polynomial. There exists a monic polynomial $q \in \Z[s]$ such that in every commutative ring $R$, whenever elements $x, y, z \in R$ satisfy $(pq)(x) = (pq)(y) = (pq)(z) = 0$, one has
\[
  xy - (x - 1)(y - 1) \,\big|\, q(x)q(y) \qquad\text{and}\qquad xyz - (x - 1)(y - 1)(z - 1) \,\big|\, q(x)q(y)q(z)
\]
in $R$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:divide}]
If $\deg p = 0$, then $p = 1$; taking $q = 1$ works because $(pq)(x) = 0$ in $R$ reads $1_R = 0_R$, so $R$ is the zero ring and divisibility holds trivially. Assume henceforth that $m = \deg p \ge 1$, and write $p(s) = \sum_{j=0}^m p_j s^j$ with $p_m = 1$.

\smallskip
\noindent\emph{Step 1.} We construct monic polynomials $f, n \in \Z[s]$ such that in every commutative ring $R$, for all $x, y_0, z_0 \in R$, the four relations
\[
  p(x)f(x) = 0, \qquad p(y_0)n(y_0) = 0, \qquad p(z_0) = 0, \qquad x y_0 z_0 = (x - 1)(y_0 - 1)(z_0 - 1)
\]
imply $f(x)n(y_0) = 0$.

Set $A = \Z[z]/(p(z))$, which is a commutative ring and a free $\Z$-module of rank $m \ge 1$. In the polynomial ring $A[y]$, define
\[
  d = y + z - 1, \qquad b = -(y - 1)(z - 1), \qquad r = \sum_{j=0}^m p_j\, b^j d^{m-j}, \qquad c = d^{m+1}, \qquad h = r + d^m c\, p(y).
\]
Viewed as polynomials in $y$ over $A$, $d$ is monic of degree~$1$ and $b$ has degree at most~$1$, so each summand $p_j b^j d^{m-j}$ has degree at most~$m$ in $y$, hence $\deg_y r \le m$. On the other hand, $d^m c\, p(y) = d^{2m+1} p(y)$ is a product of monic polynomials in $A[y]$ of degrees $2m + 1$ and $m$, hence is monic of degree $3m + 1 > m$. Thus $h \in A[y]$ is monic of degree $3m + 1$, and the quotient ring $M = A[y]/(h)$ is a free $A$-module of rank $3m + 1$, hence a free $\Z$-module of finite positive rank $m(3m + 1)$. Let $n(s), e(s) \in \Z[s]$ be the characteristic polynomials of the $\Z$-linear multiplications by $y$ and by $-c\,p(y)$ on $M$. Both $n$ and $e$ are monic of degree $m(3m + 1)$, and by the Cayley--Hamilton theorem applied to $1 \in M$, $h(y)$ divides both $n(y)$ and $e(-c\,p(y))$ in $A[y]$. Define $f = e \circ p \in \Z[s]$, which is monic of degree $m^2(3m + 1)$.

Now let $x, y_0, z_0 \in R$ satisfy the four displayed equations. Because $p(z_0) = 0$, sending $z \mapsto z_0$ and $y \mapsto y_0$ defines a ring homomorphism $\Phi \colon A[y] \to R$. Expanding the fourth equation gives
\[
  0 = x y_0 z_0 - (x - 1)(y_0 - 1)(z_0 - 1) = x(y_0 + z_0 - 1) + (y_0 - 1)(z_0 - 1) = \Phi(d)\,x - \Phi(b),
\]
so $\Phi(b) = \Phi(d)\,x$ in $R$. Consequently,
\[
  \Phi(r) = \sum_{j=0}^m p_j \bigl(\Phi(d)x\bigr)^j \Phi(d)^{m-j} = \Phi(d)^m p(x), \quad \Phi(h) = \Phi(d)^m E \quad\bigl(E = p(x) + \Phi(c)p(y_0)\bigr).
\]
Applying $\Phi$ to the divisibilities $h \mid n(y)$ and $h \mid e(-c\,p(y))$ in $A[y]$ yields elements $u, v \in R$ with $n(y_0) = \Phi(d)^m E u$ and $e(-\Phi(c)p(y_0)) = \Phi(d)^m E v$. Since $p(x) - (-\Phi(c)p(y_0)) = E$ divides $e(p(x)) - e(-\Phi(c)p(y_0))$, there exists $k \in R$ such that
\[
  f(x) = e(p(x)) = \Phi(d)^m E v + E k = E\bigl(\Phi(d)^m v + k\bigr).
\]
Using $f(x)p(x) = 0$ and $n(y_0)p(y_0) = 0$ in $R$ (without cancelling $\Phi(d)$ or any other factor), we compute
\begin{align*}
  f(x)n(y_0) &= f(x)\,\Phi(d)^m u\,\bigl(p(x) + \Phi(c)p(y_0)\bigr)
  = \Phi(c)\Phi(d)^m u\, p(y_0)\, f(x) \\
  &= \Phi(c)\Phi(d)^m u\, p(y_0)\, E\bigl(\Phi(d)^m v + k\bigr)
  = \Phi(c)\,\bigl(\Phi(d)^m E u\bigr)\, p(y_0)\,\bigl(\Phi(d)^m v + k\bigr) \\
  &= \Phi(c)\, n(y_0)p(y_0)\,\bigl(\Phi(d)^m v + k\bigr) = 0.
\end{align*}

\smallskip
\noindent\emph{Step 2.} Let $l(s) \in \Z[s]$ be the characteristic polynomial of multiplication by $1 - s$ on the free rank-$m$ abelian group $\Z[s]/(p(s))$; then $l$ is monic and $p(s)$ divides $l(1 - s)$ in $\Z[s]$. Set $q = f n l \in \Z[s]$, which is monic (of degree $m(3m^2 + 4m + 2)$). Let $x, y, z \in R$ satisfy $(pq)(x) = (pq)(y) = (pq)(z) = 0$.

For the pair divisibility, $xy - (x - 1)(y - 1) = x + y - 1 = x - (1 - y)$ divides $l(x) - l(1 - y)$ in $R$. Writing $l(1 - s) = p(s)\tilde{l}(s)$ in $\Z[s]$, we have $l(1 - y)q(y) = \tilde{l}(y)(pq)(y) = 0$. Thus $x + y - 1$ divides $\bigl(l(x) - l(1 - y)\bigr)q(y) = l(x)q(y)$, and multiplying by $f(x)n(x)$ shows that $xy - (x - 1)(y - 1)$ divides $q(x)q(y)$.

For the triple divisibility, define $\delta = xyz - (x - 1)(y - 1)(z - 1)$ and $w = n(x)l(x)\,f(y)l(y)\,q(z)$ in $R$, and consider the ideal $\mathfrak{a} = \{a \in R : \delta \mid a w\} \subseteq R$. Plainly $\delta \in \mathfrak{a}$. Furthermore,
\[
  p(x)f(x)w = (pq)(x)\,f(y)l(y)q(z) = 0, \quad p(y)n(y)w = n(x)l(x)\,(pq)(y)\,q(z) = 0,
\]
and $p(z)w = n(x)l(x)f(y)l(y)\,(pq)(z) = 0$, so $p(x)f(x)$, $p(y)n(y)$, and $p(z)$ all belong to $\mathfrak{a}$. Passing to the quotient ring $R/\mathfrak{a}$, the classes of $x, y, z$ satisfy all four hypotheses of Step~1, whence $f(x)n(y) \in \mathfrak{a}$. By definition of $\mathfrak{a}$, $\delta$ divides $f(x)n(y)w = q(x)q(y)q(z)$ in $R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lattice}]
If $g = 0$, then $V = 0$ and taking $W = 0$, $\iota = \id_0$, and $S = 0$ satisfies all claims since $\Lambda^2(0) = \Lambda^3(0) = 0$. Assume $g \ge 1$. Let $p(s) = \det(s I_g - T) \in \Z[s]$ be the characteristic polynomial of $T$, which is monic of degree $g \ge 1$, and let $q \in \Z[s]$ be a monic polynomial given by Lemma~\ref{lem:divide} for $p$. Identify $\Z[s]^g$ with $V[s] = V \otimes_{\Z} \Z[s]$, and define
\[
  W = V[s] \big/ (s I_g - T)q(s) V[s], \qquad S \colon W \to W,\quad S([P(s)]) = [s P(s)].
\]
Because $(s I_g - T)q(s)$ is a monic matrix polynomial of degree $1 + \deg q$, polynomial division with remainder shows that $W$ is a free abelian group of rank $g(1 + \deg q)$. Under the evaluation isomorphism $V[s]/(s I_g - T)V[s] \xrightarrow{\sim} V$ ($[v] \mapsto v$ for $v \in V$, with $[s v] = [T v]$), multiplication by the scalar polynomial $q(s)$ induces an injective homomorphism $\iota \colon V \to W$, $\iota(v) = [q(s)v]$, satisfying $\iota(Tv) = [q(s)s v] = S(\iota(v))$. Its cokernel $W / \iota(V) \cong V[s] / q(s)V[s] \cong (\Z[s]/(q(s)))^g$ is free of rank $g \deg q$ because $q$ is monic. Moreover, since $p(s) I_g = (s I_g - T)\adj(s I_g - T)$ in $M_g(\Z[s])$, for every $P(s) \in V[s]$ we have
\[
  p(s)q(s) P(s) = (s I_g - T)q(s)\bigl(\adj(s I_g - T)P(s)\bigr),
\]
so $(pq)(S) = 0$ on $W$.

Inside $\mathrm{End}_{\Z}(W \otimes W \otimes W)$, the three commuting endomorphisms $x = S \otimes \id_W \otimes \id_W$, $y = \id_W \otimes S \otimes \id_W$, and $z = \id_W \otimes \id_W \otimes S$ generate a commutative subring $\mathcal{R}_3 = \Z[x,y,z]$ in which $(pq)(x) = (pq)(y) = (pq)(z) = 0$. By Lemma~\ref{lem:divide} applied to $\mathcal{R}_3$, there exists $\Psi_3 \in \mathcal{R}_3$ such that
\[
  \bigl(S^{\otimes 3} - (S - \id_W)^{\otimes 3}\bigr) \circ \Psi_3 = \bigl(xyz - (x-1)(y-1)(z-1)\bigr)\Psi_3 = q(x)q(y)q(z) = q(S)^{\otimes 3}.
\]
Evaluating both sides on $[v_1] \otimes [v_2] \otimes [v_3] \in W^{\otimes 3}$ for any $v_1, v_2, v_3 \in V \subset V[s]$ yields
\[
  \bigl(S^{\otimes 3} - (S - \id_W)^{\otimes 3}\bigr)\bigl(\Psi_3([v_1] \otimes [v_2] \otimes [v_3])\bigr) = \iota(v_1) \otimes \iota(v_2) \otimes \iota(v_3).
\]
Applying the alternating quotient $\pi_3 \colon W^{\otimes 3} \twoheadrightarrow \Lambda^3 W$, which intertwines $F^{\otimes 3}$ with $\Lambda^3 F$ for every endomorphism $F$ of $W$, shows that $(\Lambda^3 \iota)(v_1 \wedge v_2 \wedge v_3) \in D_3(S)(\Lambda^3 W)$. Since pure wedges span $\Lambda^3 V$, we obtain $(\Lambda^3 \iota)(\Lambda^3 V) \subseteq D_3(S)(\Lambda^3 W)$. Repeating the argument on $W \otimes W$ (take $z=x$ in the lemma) with $\mathcal{R}_2 = \Z[S \otimes \id_W, \id_W \otimes S]$ gives $(\Lambda^2 \iota)(\Lambda^2 V) \subseteq D_2(S)(\Lambda^2 W)$. Both arguments use the same $q,W,S,\iota$. We only project a tensor preimage and require no descent of $\Psi_3$ to exterior powers.
\end{proof}

\begin{corollary}[Two-step successive extension]\label{cor:two-step}
For every $g \ge 0$ and every endomorphism $T$ of $V = \Z^g$, there exist finite-rank free abelian groups $V \subseteq W_1 \subseteq W_2$ of ranks $g \le g_1 \le g_2$ with $W_1 / V$ and $W_2 / W_1$ free, together with endomorphisms $S_1$ of $W_1$ extending $T$ and $S_2$ of $W_2$ extending $S_1$, such that:
\begin{enumerate}
\item[(i)] $\Lambda^3 V \subseteq D_3(S_1)(\Lambda^3 W_1) \subseteq D_3(S_2)(\Lambda^3 W_2)$;
\item[(ii)] $\Lambda^2 W_1 \subseteq D_2(S_2)(\Lambda^2 W_2)$, and reducing modulo~$2$ gives $\Lambda^2(W_1 \otimes \Z/2) \subseteq D_2(S_2)\bigl(\Lambda^2(W_2 \otimes \Z/2)\bigr)$;
\item[(iii)] in any $\Z$-basis of $W_2$ extending a $\Z$-basis of $W_1$ that extends the standard basis of $V$, the matrix of $S_2$ has the $3 \times 3$ block upper-triangular form
\[
  S_2 = \begin{pmatrix} T & C_1 & C_2 \\ 0 & B_1 & C_3 \\ 0 & 0 & B_2 \end{pmatrix}.
\]
\end{enumerate}
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:lattice} to $(V,T)$ to obtain $(W_1,S_1)$, identifying $V$ with its image along the split injection $\iota_1$, and apply Theorem~\ref{thm:lattice} a second time to $(W_1,S_1)$ to obtain $(W_2,S_2)$. Because $W_1/V$ and $W_2/W_1$ are free, $\Lambda^k V \subseteq \Lambda^k W_1 \subseteq \Lambda^k W_2$ are direct summands and adapted bases exist, in which invariance of $V$ and $W_1$ under $S_2$ forces the displayed block upper-triangular matrix. Lifting any element of $\Lambda^2(W_1 \otimes \Z/2) \cong (\Lambda^2 W_1) \otimes \Z/2$ to $\Lambda^2 W_1$, taking a preimage under $D_2(S_2)$ in $\Lambda^2 W_2$, and reducing modulo~$2$ gives~(ii).
\end{proof}

\begin{remark}[Edge cases, necessity of enlargement and non-equivariant splitting]\label{rem:edge-lattice}
Theorem~\ref{thm:lattice} imposes no nonsingularity or semisimplicity assumption on $T$ (for instance, $T = 0$ has $p(s) = s^g$). Enlarging $V$ is indispensable already in rank $g = 2$ modulo~$2$ and rank $g = 3$ over $\Z$:
\begin{itemize}
\item For $g = 2$ and any $T \in M_2(\Z)$, $D_2(T)$ acts on $\Lambda^2 \Z^2 \cong \Z$ as multiplication by $\det(T) - \det(T - I_2) = \tr(T) - 1$, which vanishes modulo~$2$ whenever $\tr(T)$ is odd. For example, $T = \diag(1,0)$ satisfies $D_2(T) = 0$ on $\Lambda^2 \Z^2$, whereas the rank-$3$ extension $S = \left(\begin{smallmatrix} 1 & 0 & 0 \\ 0 & 0 & 1 \\ 0 & 0 & 0 \end{smallmatrix}\right)$ satisfies $D_2(S)(e_1 \wedge e_3) = e_1 \wedge e_2$.
\item Although $W / \iota(V)$ is free as an abelian group, the short exact sequence $0 \to V \xrightarrow{\iota} W \to W/\iota(V) \to 0$ cannot in general split as $\Z[s]$-modules: an equivariant retraction $r \colon W \to V$ ($r \circ S = T \circ r$, $r \circ \iota = \id_V$) would satisfy $(\Lambda^3 r)\bigl(D_3(S)(\xi)\bigr) = D_3(T)\bigl((\Lambda^3 r)(\xi)\bigr)$, forcing $D_3(T)$ to be surjective on $\Lambda^3 V$ itself, which fails for $T = \diag(3,5,17)$ where $\im D_3(T) = 127\,\Lambda^3 \Z^3$.
\item A single application of Theorem~\ref{thm:lattice} controls $\Lambda^2 V$ inside $\Lambda^2 W_1$, but gives no guarantee for mixed exterior squares in $\Lambda^2 W_1$: for instance, extending $(V,T) = (\Z^3, I_3)$ to $W_1 = \Z^4$ by $S_1 = \diag(1,1,1,0)$ satisfies $\Lambda^k V \subseteq D_k(S_1)(\Lambda^k W_1)$ for $k = 2, 3$, yet $D_2(S_1)(e_i \wedge e_4) = 0$ for $1 \le i \le 3$, so $e_i \wedge e_4 \notin \im D_2(S_1)$ even modulo~$2$. This explains why Corollary~\ref{cor:two-step} applies Theorem~\ref{thm:lattice} a second time to all of $(W_1,S_1)$.
\end{itemize}
\end{remark}

\section{Realizing lattice extensions by fusion bands}\label{sec:bands}

We next realize block upper-triangular extensions of the linking matrix $T$ geometrically by smooth ribbon concordances in $S^3$.

\begin{proposition}\label{prop:bands}
Let $K \subset S^3$ be an oriented knot with a Seifert surface $F$ of genus $g \ge 0$, a derivative $L = L_1 \cup \dots \cup L_g$ on $F$, dual curves $\alpha = (\alpha_1,\dots,\alpha_g)$, and linking matrix $T \in M_g(\Z)$ (with $L = \emptyset$, $\alpha = \emptyset$, and $T$ the empty $0 \times 0$ matrix when $g = 0$). For every integer $h \ge 0$ and every pair of integral matrices $C \in M_{g \times h}(\Z)$ and $B \in M_h(\Z)$, there exists an oriented knot $K' \subset S^3$ smoothly ribbon concordant to $K$ (from $K$ to $K'$), admitting a Seifert surface $F' \subset S^3$ of genus $g + h$, a derivative $L' = L \cup c_1 \cup \dots \cup c_h$ on $F'$ such that $c_1,\dots,c_h$ bound pairwise disjoint embedded $2$-disks $\Delta'_1,\dots,\Delta'_h \subset S^3$ disjoint from $L$ and from $\alpha_1,\dots,\alpha_g$ and their push-offs, and dual curves $\alpha' = (\alpha_1,\dots,\alpha_{g+h})$ with linking matrix $\left(\begin{smallmatrix} T & C \\ 0 & B \end{smallmatrix}\right)$.
\end{proposition}

\begin{proof}
If $h = 0$, take $(K',F',L',\alpha') = (K,F,L,\alpha)$. Assume $h \ge 1$. Choose $h$ small pairwise disjoint embedded $2$-disks $\Delta_1,\dots,\Delta_h$ inside a collar neighborhood of $\partial F = K$ in $\inter(F)$, disjoint from all $L_i$ and $\alpha_i$ ($1 \le i \le g$), and set $F^\circ = F \setminus \bigcup_{j=1}^h \inter(\Delta_j)$. For each $1 \le j \le h$, let $c_j \subset \inter(F^\circ)$ be a simple closed curve concentric with $\partial \Delta_j$, bounding a slightly larger disk $\Delta'_j \supset \Delta_j$ on $F$ such that $\Delta'_1,\dots,\Delta'_h$ are pairwise disjoint and miss $L_1,\dots,L_g$ and $\alpha_1,\dots,\alpha_g$ and their push-offs. Reserve pairwise disjoint return arcs in the collar from each hole to its own outer foot, crossing only its own $c_j$ once. Let $b_1,\dots,b_h \subset S^3$ be pairwise disjoint oriented bands whose interiors lie in $S^3 \setminus F^\circ$, each joining an arc on $\partial \Delta_j$ to an arc on $K = \partial F$ compatibly with the boundary orientation of $F^\circ$ (the interiors of the bands $b_r$ are allowed to intersect the open puncture disks $\inter(\Delta_s)$, hence also $\Delta'_s$). Then $F' = F^\circ \cup \bigcup_{j=1}^h b_j \subset S^3$ is a compact, connected, oriented surface with a single boundary component $K' = \partial F'$ and Euler characteristic $\chi(F') = \chi(F) - h - h = 1 - 2(g + h)$, so $F'$ has genus $g + h$. Because $\partial \Delta_1 \cup \dots \cup \partial \Delta_h$ is an $h$-component unlink split from $K$ in $S^3$ (bounding the disjoint disks $\Delta_1,\dots,\Delta_h$ away from $K$) and $K'$ is obtained by $h$ band fusions connecting $K$ to the components of this unlink, $K$ is smoothly ribbon concordant to $K'$ in $S^3 \times [0,1]$.

For each $1 \le j \le h$, orient $c_j$ and define a simple closed curve $\alpha_{g+j} \subset \inter(F')$ running once along the core of $b_j$ and returning through the boundary collar of $F^\circ$ near the feet of $b_j$ so that $c_r \cdot_{F'} \alpha_{g+j} = \delta_{rj}$ and $\alpha_{g+j}$ is disjoint from $L_1,\dots,L_g$, $\alpha_1,\dots,\alpha_g$, and $\alpha_{g+r}$ ($r \neq j$). Since the $2(g + h)$ curves $L_1,\dots,L_g,c_1,\dots,c_h,\alpha_1,\dots,\alpha_{g+h}$ realize the standard symplectic intersection matrix on $H_1(F';\Z) \cong \Z^{2(g+h)}$, the classes of $L' = L \cup c_1 \cup \dots \cup c_h$ form a basis of a rank-$(g + h)$ direct summand of $H_1(F';\Z)$. Each $c_j$ bounds $\Delta'_j$ disjointly from $L$ and from $\Delta'_r$ ($r \neq j$) and has surface framing zero on $F^\circ \subset F'$, so the Seifert form of $F'$ vanishes on the span of $L'$; thus $L'$ is a derivative on $F'$. Because $\Delta'_r$ is disjoint from $\alpha_i^-$ for every $1 \le i \le g$, $\lk_{S^3}(c_r,\alpha_i^-) = 0$, giving the first $g$ columns $\binom{T}{0}$ of the new linking matrix.

It remains to prescribe the last $h$ columns $\binom{C}{B}$. In $H_1(F^\circ;\Z) \cong \Z^{2g+h}$, the homology classes $[L_1],\dots,[L_g]$ and $[c_1],\dots,[c_h]$ are primitive and extend (together with $[\alpha_1],\dots,[\alpha_g]$) to an integral basis. By Alexander duality via linking number in $S^3$, namely $H_1(S^3 \setminus F^\circ;\Z) \cong H^1(F^\circ;\Z) \cong \Hom(H_1(F^\circ;\Z),\Z)$, every vector in $\Z^{g+h}$ is realized as the vector of linking numbers of $(L_1,\dots,L_g,c_1,\dots,c_h)$ with some closed loop $\gamma_j$ in the connected open $3$-manifold $S^3 \setminus F^\circ$. Fix the return arcs, short end segments and reference push-offs. Splicing $\gamma_j$ into the interior of a reference core for $b_j$ shifts the $j$-th new column of $\lk_{S^3}(-,\alpha_{g+j}^-)$ by that vector. Indeed the two parallel connecting arcs cancel in homology in the complement of the derivative, and on the modified interior the push-off is parallel to its core. Choose the difference between the desired and reference column independently for each $j$. Then by general position of $1$-manifolds in the $3$-manifold $S^3 \setminus F^\circ$, the modified band cores can be made smoothly embedded and pairwise disjoint, and framed to extend the surface orientation.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.95, every node/.style={font=\footnotesize}]
  \draw[thick, rounded corners=10pt] (-6.3,-2.50) rectangle (6.3,2.45);
  \node[anchor=north west, font=\small] at (-6.10,2.32) {$F$ (collar near $\partial F = K$)};

  \draw[thick, dashed, rounded corners=8pt, fill=gray!8] (-5.95,-0.45) rectangle (-2.45,1.65);
  \node[font=\small] at (-4.20,1.32) {original $L_i, \alpha_i$};
  \draw[thick] (-4.65,0.52) ellipse (0.60 and 0.35);
  \draw[thick] (-4.25,0.52) arc (180:360:0.35 and 0.17);
  \draw[thick, densely dotted] (-3.55,0.52) arc (0:180:0.35 and 0.17);
  \node at (-4.20,-0.14) {($1 \le i \le g$)};

  \draw[thick, dashed, rounded corners=8pt, fill=gray!6] (-1.85,-1.95) rectangle (1.95,1.65);
  \node[font=\small] at (0.05,1.32) {first batch ($h_1$)};
  \draw[thick] (-0.75,0.42) circle (0.37);
  \draw[thick, fill=white] (-0.75,0.42) circle (0.18);
  \node at (-0.75,0.96) {$c_r, \Delta_r$};
  \draw[thick] (0.95,0.42) circle (0.37);
  \draw[thick, fill=white] (0.95,0.42) circle (0.18);
  \node at (0.95,0.96) {$c_{r'}, \Delta_{r'}$};

  \draw[thick, ->] (0.89,0.24) .. controls (0.89,-0.95) and (0.89,-1.65) .. (0.89,-2.50);
  \draw[thick] (1.03,0.24) .. controls (1.03,-0.95) and (1.03,-1.65) .. (1.03,-2.50);
  \node[anchor=east] at (0.82,-1.35) {$b_{r'}, \alpha_{g+r'}$};

  \draw[thick, dash dot] (-3.05,0.42) .. controls (-2.15,0.42) and (-1.55,-0.38) .. (-0.75,0.05);
  \node[align=center] at (-4.25,-1.48) {triple-infection wedge arcs\\($i \le g_1$, disjoint from $\Delta'_s$)};
  \draw[->, thin] (-2.62,-1.22) .. controls (-2.15,-0.95) and (-2.05,-0.45) .. (-1.98,-0.02);

  \draw[thick, rounded corners=8pt, fill=gray!16] (2.25,-1.95) rectangle (6.08,1.65);
  \node[font=\small] at (4.16,1.32) {second batch ($h_2$)};
  \draw[thick, fill=white] (3.35,0.45) circle (0.38);
  \draw[thick] (3.35,0.45) circle (0.18);
  \draw[thick, fill=white] (5.32,0.45) circle (0.38);
  \draw[thick] (5.32,0.45) circle (0.18);
  \node[align=center, font=\scriptsize] at (3.72,-0.88) {protected $\Delta'_s \supset \Delta_s$\\($c_s = \partial \Delta'_s$ unlinked)};

  \draw[thick] (5.26,0.27) .. controls (5.26,-1.25) and (5.26,-1.85) .. (5.26,-2.50);
  \draw[thick] (5.40,0.27) .. controls (5.40,-1.25) and (5.40,-1.85) .. (5.40,-2.50);
  \node[anchor=west] at (5.44,-1.40) {$b_s$};
\end{tikzpicture}
\caption{Band positions on the collar in Lemma~\ref{lem:two-batches} (schematic). First-batch bands $b_r$, dual curves $\alpha_i$ ($i \le g_1$), and triple-infection wedge arcs avoid the protected disks $\Delta'_s$ bounded by the second-batch derivative circles $c_s$.}\label{fig:bands}
\end{figure}

\begin{lemma}[Protected second-batch disks]\label{lem:two-batches}
Suppose $h = h_1 + h_2$ ($h_1, h_2 \ge 0$) and the target $(g + h_1 + h_2) \times (g + h_1 + h_2)$ matrix in Proposition~\ref{prop:bands} has the $3 \times 3$ block upper-triangular form of Corollary~\ref{cor:two-step}\textup{(iii)} with block sizes $(g, h_1, h_2)$ and $g_1 = g + h_1$. Then the bands $b_1,\dots,b_h$ and curves on $F'$ in Proposition~\ref{prop:bands} can be chosen so that:
\begin{enumerate}
\item[(i)] all first-batch bands $b_1,\dots,b_{h_1}$ and all dual curves $\alpha_1,\dots,\alpha_{g_1}$ (together with small push-offs) are disjoint from the second-batch disks $\Delta'_{h_1+1},\dots,\Delta'_{h_1+h_2}$ and from the second-batch bands $b_{h_1+1},\dots,b_{h_1+h_2}$;
\item[(ii)] there is a compact connected subsurface $F'_1\subset\inter(F')$ containing the first $g_1$ dual curves and their paired derivative curves in its interior, disjoint from all second-batch disks $\Delta'_s$ and bands $b_s$. The planar neighborhoods for any selection among those dual curves can be taken in $\inter(F'_1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Reserve disjoint collar patches with feet, disks and return arcs for both batches as in Figure~\ref{fig:bands}. Keep the second disks filled while applying Proposition~\ref{prop:bands} to the first $h_1$ holes with columns $\binom{C_1}{B_1}$. The first band interiors avoid the whole unpunctured second patches. Their feet and the return arcs avoid these patches by construction. Thus the second disks miss the first bands and all the old and first dual curves, including small push-offs.

Now puncture the second patches on the surface already carrying the first bands. Apply the same Alexander duality argument to this new punctured surface. Its homology has the basis consisting of the previous symplectic basis together with the $h_2$ new hole classes. Thus the prescribed columns with blocks $C_2,C_3,B_2$ can all be attained while the second band interiors avoid the first bands. Take the push-offs sufficiently small after all attachments. This gives~(i), with the zero lower-left blocks following from geometric avoidance. A second band can pass through the interior of a second hole and its foot lies on a hole boundary. None of this changes the annular surface framing along $c_s$.

For~(ii), on the first enlarged surface trim a thin open outer collar containing the future outer feet. Remove open disks slightly larger than the closed second disks, still disjoint from the first bands and all retained curves. The remaining compact connected surface embeds away from the second attachments in $F'$. Cutting it along any selected first $g_1$ dual curves leaves it connected. Otherwise a nonempty signed sum of selected curves would be homologous to a sum of boundary components, contradicting intersection with the retained derivative curves. The planar construction in Proposition~\ref{prop:infect} therefore works in its interior. These choices also apply with either batch empty.
\end{proof}

\section{Zero-solvability of links in homology spheres}\label{sec:zero}

Martin \cite[Corollary~4.2]{Ma22} characterizes smoothly $0$-solvable zero-linking links in $S^3$. The method of \cite[Theorem~6.6]{DMOP} needs the sufficient direction after infection, in a possibly different homology sphere. The cobordisms from $S^3$ provide the smooth integral homology ball used below.

\begin{proposition}\label{prop:zero}
Let $Y = \partial V$ be the oriented boundary of a smooth compact integral homology $4$-ball $V$, and let $L = L_1 \cup \dots \cup L_g \subset Y$ ($g \ge 0$) be an oriented link with vanishing pairwise linking numbers such that $\TL(L) = 0$, $\SL(L) = 0$, and $\Arf(L_i) = 0$ for all $1 \le i \le g$. Then $L$ is smoothly $0$-solvable.
\end{proposition}

\begin{proof}
If $g = 0$, then $L = \emptyset$, $M_{\emptyset} = Y = \partial V$, $H_1(M_{\emptyset}) = H_1(V) = 0$, and $H_2(V) = 0$, so $W = V$ is a smooth $0$-solution (with $k = 0$). Assume henceforth that $g \ge 1$.

Form $V_L$ by attaching $g$ four-dimensional $2$-handles to $V$ along $L_1,\dots,L_g \subset Y$ with $0$-framing, so $\partial V_L = M_L$ and $H_1(V_L;\Z) = 0$. Choose pairwise boundary-disjoint, mutually transverse Seifert surfaces $G_1,\dots,G_g \subset Y$ as in Definition~\ref{def:derivative}(5). Pushing $G_i$ slightly into $V$ and capping with the $i$-th $2$-handle core gives embedded closed oriented surfaces $\widetilde{G}_1,\dots,\widetilde{G}_g \subset \inter(V_L)$ with trivial normal bundles ($\widetilde{G}_i \cdot \widetilde{G}_j = 0$ for all $i, j$) whose classes form a basis of $H_2(V_L;\Z) \cong \Z^g$. Thus the form is zero and $w_2(V_L)=0$ by the same evaluation argument as in Remark~\ref{rem:cot-compare}. Since $H^1(V_L;\Z/2)=0$, there is a unique spin structure $\mathfrak{s}_{V_L}$. Restricting $\mathfrak{s}_{V_L}$ endows $M_L = \partial V_L$ with a spin structure $\mathfrak{s}_{M_L}$ whose restriction to $Y \setminus \inter\nu(L) = V \cap M_L$ coincides with the unique spin structure $\mathfrak{s}_Y$ of $Y$.

In $M_L$, cap each $G_i$ with the $i$-th meridional surgery disk to obtain closed oriented surfaces $\widehat{G}_1,\dots,\widehat{G}_g \subset M_L$ whose pairwise and triple intersections all lie inside $Y \setminus \nu(L)$. Applying the Pontryagin--Thom collapse to tubular neighborhoods of $\widehat{G}_1,\dots,\widehat{G}_g$ defines a smooth map $f = (f_1,\dots,f_g) \colon M_L \to T^g = (S^1)^g$ inducing the isomorphism $H_1(M_L;\Z) \xrightarrow{\sim} \Z^g$ sending the meridians of $L$ to the standard basis, such that for every subset $I \subseteq \{1,\dots,g\}$, the tuple of chosen noncollapsed regular values in $T^I$ (denoted $*$) is a regular value of the coordinate projection $\pi_I \circ f \colon M_L \to T^I$ with transverse preimage $\bigcap_{i \in I} \widehat{G}_i$.

We claim that $(M_L, \mathfrak{s}_{M_L}, f)$ represents $0$ in $\Omega_3^{\Spin}(T^g)$. For the coefficient groups and the Arf identification see \cite[Introduction and Proposition~3.8]{KT}. In the pair $(Z\times S^1,Z\times\{1\})$, projection splits the inclusion and the quotient is the reduced suspension of $Z$ with a disjoint basepoint. The relative summand in spin bordism is read by taking the framed inverse image of a regular circle value away from $1$. Iterating the splitting $\Omega_d^{\Spin}(Z \times S^1) \cong \Omega_d^{\Spin}(Z) \oplus \Omega_{d-1}^{\Spin}(Z)$ gives
\[
  \Omega_3^{\Spin}(T^g) \cong \bigoplus_{I \subseteq \{1,\dots,g\},\, |I| \le 3} \Omega_{3 - |I|}^{\Spin},
\]
where the $I$-summand is the spin bordism class of the transverse preimage $(\pi_I \circ f)^{-1}(*)$ equipped with the spin structure induced from its normal framing:
\begin{itemize}
\item $|I| = 0$: $\Omega_3^{\Spin} = 0$.
\item $|I| = 3$, $I = \{i < j < k\}$: the signed count of triple intersection points $G_i \cap G_j \cap G_k$ in $\Omega_0^{\Spin} \cong \Z$, which equals $\pm\bar{\mu}_L(ijk) = 0$ since $\TL(L) = 0$.
\item $|I| = 2$, $I = \{i < j\}$: the closed curves $a_1,\dots,a_r$ of $G_i \cap G_j \subset Y \setminus \nu(L)$, framed by $(\vec{n}_{G_i},\vec{n}_{G_j})$. Inside $(Y,\mathfrak{s}_Y)$, a $0$-framed curve bounds a Seifert surface pushed into $Y \times [0,1]$ compatibly with the spin structure and hence represents $0 \in \Omega_1^{\Spin} \cong \Z/2$, while each framing twist changes the induced spin structure on $S^1$ by $1 \in \Z/2$. Thus the $\{i,j\}$-summand is
\[
  \sum_{u=1}^r \lk_Y(a_u, a_u^+) \equiv \sum_{u,v=1}^r \lk_Y(a_u, a_v^+) \equiv \bar{\mu}_L(iijj) = 0 \pmod{2},
\]
because off-diagonal pairs $\{u,v\}$ ($u \neq v$) appear twice with $\lk_Y(a_u,a_v^+) = \lk_Y(a_u,a_v) = \lk_Y(a_v,a_u^+)$ and $\SL(L) = 0$.
\item $|I| = 1$, $I = \{i\}$: the closed spin surface $\widehat{G}_i$, whose spin quadratic refinement on $H_1(\widehat{G}_i;\Z/2)$ sends a simple closed curve $a \subset G_i$ to $\lk_Y(a, a^+) \bmod 2$ by the preceding item. Its class in $\Omega_2^{\Spin} \cong \Z/2$ is therefore $\Arf(L_i) = 0$.
\end{itemize}

Consequently, there exist a compact smooth spin $4$-manifold $W_0$ with $\partial W_0 = M_L$ (extending $\mathfrak{s}_{M_L}$) and a smooth map $F_0 \colon W_0 \to T^g$ extending $f$. Replacing $W_0$ by the connected component containing the connected $3$-manifold $M_L$, we may assume $W_0$ is connected. Because $f_* \colon H_1(M_L;\Z) \xrightarrow{\sim} \Z^g = \pi_1(T^g)$ is onto, $(F_0)_* \colon \pi_1(W_0) \to \Z^g$ is surjective, and since $\pi_1(W_0)$ is finitely generated while $\Z^g$ is finitely presented, $\ker(F_0)_*$ is normally generated by finitely many pairwise disjoint embedded circles $\gamma_1,\dots,\gamma_s \subset \inter(W_0)$. Indeed choose a finite presentation of the target on the images of generators of the source and realize the relators by disjoint loops by general position. Each oriented normal $3$-bundle over a circle is trivial. The two framing classes differ by the generator of $\pi_1 SO(3)=\Z/2$, which exchanges the two spin structures on the circle. Choose the bounding one, so the product spin structure on $D^2\times S^2$ matches on $S^1\times S^2$. On each old neighborhood $S^1\times D^3$ the map is nullhomotopic by retraction to a kernel loop. A collar homotopy to a constant therefore extends the boundary map over each replacement. Removing codimension-three loops preserves fundamental group by general position. Van Kampen then quotients by exactly their normal closure, giving a smooth connected spin filling $W_1$ with $\pi_1(W_1)\cong\Z^g$ via the extended map.

In particular, $i_* \colon H_1(M_L;\Z) \xrightarrow{\sim} H_1(W_1;\Z) \cong \Z^g$ is an isomorphism and $H_1(W_1,M_L;\Z) = 0$. By Poincar\'e--Lefschetz duality and the Universal Coefficient Theorem,
\[
  H_2(W_1;\Z) \cong H^2(W_1,M_L;\Z) \cong \Hom\bigl(H_2(W_1,M_L;\Z),\Z\bigr)
\]
is free of finite rank, and $H_2(W_1,M_L;\Z) \cong H^2(W_1;\Z) \cong \Hom(H_2(W_1;\Z),\Z)$ is free of the same rank because $\Ext_{\Z}^1(H_1(W_1;\Z),\Z) = \Ext_{\Z}^1(\Z^g,\Z) = 0$. From the exact sequence of $(W_1,M_L)$, the map $H_2(W_1;\Z) \to H_2(W_1,M_L;\Z)$ is surjective between free abelian groups of equal finite rank, hence an isomorphism. Thus the intersection form of $W_1$ is unimodular, and it is even because $W_1$ is spin.

To obtain a hyperbolic form, put $X=W_1\cup_{M_L}(-V_L)$. The spin structures agree along the gluing locus. The inclusion $H_2(M_L)\to H_2(V_L)$ is an isomorphism since the capped $\widehat G_i$, dual to the meridians, map to the basis $[\widetilde G_i]$ by pushing the caps into the handles. Together with $H_1(M_L)\cong H_1(W_1)$ and $H_1(V_L)=0$, Mayer--Vietoris gives $H_1(X)=0$ and $H_2(W_1)\cong H_2(X)$ isometrically, using interior representatives. Hence the interior connected sum $W=W_1\#(-X)$ still induces an isomorphism on $H_1$ from its boundary and has form $Q\oplus(-Q)$, where $Q$ is the form of $W_1$. We require no control of $\pi_1(W)$ at level zero.

Choose any basis $e_i$ for $Q$ and the integral $Q$-dual basis $e_i^*$. The vectors $a_i=(e_i,e_i)$ and $d_i=(e_i^*,0)$ form a basis with $a_i\cdot a_j=0$ and $a_i\cdot d_j=\delta_{ij}$. The symmetric matrix $(d_i\cdot d_j)$ has even diagonal, so it equals $C+C^\mathsf{T}$ for an integral matrix $C$ (take half the diagonal and the strict upper triangle). Replacing $d_i$ by $d_i-\sum_j C_{ij}a_j$ gives a hyperbolic basis, possibly empty.

Realize each class as the zero set of a transverse section of a complex line bundle with boundary trivialization and relative first Chern class its Poincar\'e dual, taking the section constant nonzero at the boundary. Connect components by tubes and arrange mutual transversality with no triple points. For two surfaces with opposite-sign intersection points choose an embedded joining arc on the first avoiding every other intersection. On the second replace the two normal disks at the ends by the annulus of small normal circles along the arc. Opposite signs allow oriented gluing, and the change bounds the normal disk bundle over the arc. A sufficiently small neighborhood avoids the remaining surfaces and the rest of the second surface. Repetition achieves the geometric pairings without changing classes. Each resulting normal Euler number is zero, hence each normal bundle is trivial. This proves the proposition.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

We use the derivative trace of \cite[Proposition~3.12 and Lemma~3.13]{PP} (see also \cite[Proposition~8.1]{CHL10}) to prove the required case of \cite[Theorem~8.9]{COT} in homology spheres. The map on meridians after compression is needed only on homology.

\begin{lemma}[{Derivative-to-knot cobordism; compare \cite[Theorem~8.9]{COT}}]\label{lem:deriv-to-knot}
Let $J \subset Y$ be an oriented knot in an integral homology $3$-sphere $Y$ with a Seifert surface $F$ of genus $g \ge 0$ and a derivative $L$ on $F$. If $L$ is smoothly (respectively topologically) $0$-solvable, then $J$ is smoothly (respectively topologically) $1$-solvable.
\end{lemma}

\begin{proof}
Let $W_L$ be a smooth (respectively topological) $0$-solution for $L$, so $\partial W_L = M_L$. We construct a smooth compact oriented $4$-manifold cobordism $E$ with $\partial E = M_J \sqcup (-M_L)$ as follows. Start with $M_J \times [0,1]$, whose boundary is $(M_J \times \{1\}) \sqcup (-M_J \times \{0\})$, and work at the $-M_J \times \{0\}$ end (equivalently, attach handles to $M_J \times [0,1]$ at level~$1$ and reverse the orientation of the trace). Because a positive push-off $F^+$ of $F$ bounds $J^+$ disjointly from $L_1,\dots,L_g \subset \inter(F)$, we have $\lk_Y(J, L_i) = 0$ for all $i$, so $J \cup L$ is a $(g+1)$-component zero-linking link in $Y$. Attach $g$ four-dimensional $2$-handles $\mathcal{H}_1^{(2)},\dots,\mathcal{H}_g^{(2)}$ to $M_J \times [0,1]$ along $L_1 \times \{0\},\dots,L_g \times \{0\}$ with the surface framing from $F$ (which equals the $0$-framing in $Y$; if $g = 0$, attach no $2$-handles). The resulting intermediate $4$-manifold $E_0$ has boundary $M_J \sqcup (-M_{J \cup L})$.

Inside $M_{J \cup L}$, view $0$-surgery on $J \cup L$ by performing $0$-surgery on $L$ first to obtain $M_L$: capping the $2g$ inner boundary circles of the connected planar surface $F \setminus \inter\nu_F(L)$ with meridional surgery disks in $M_L$ exhibits $J$ as the boundary of an embedded $2$-disk $\Delta_J \subset M_L$ whose surface framing agrees with the $0$-framing of $J$ in $Y$. Performing $0$-surgery on this $0$-framed unknot $J \subset M_L$ shows that $M_{J \cup L} \cong M_L \# (S^1 \times S^2)$, where the embedded $2$-sphere $\Sigma = \Delta_J \cup (\text{$J$-surgery cap}) \subset M_{J \cup L}$---equivalently, the capped Seifert surface $\widehat{F} \subset M_J$ compressed along the $2$-handle cores of $L_1,\dots,L_g$---is the belt sphere $\{*\} \times S^2$ of the $S^1 \times S^2$ summand. Attaching one $4$-dimensional $3$-handle $\mathcal{H}^{(3)}$ to $E_0$ along $\Sigma \subset M_{J \cup L}$ surgeries out this $S^1 \times S^2$ summand and yields a smooth compact oriented $4$-manifold $E = E_0 \cup_{\Sigma} \mathcal{H}^{(3)}$ with $\partial E = M_J \sqcup (-M_L)$. Glue $E$ and $W_L$ along $M_L$ to form $W_J = E \cup_{M_L} W_L$, which has oriented boundary $\partial W_J = M_J$.

We compute the homological maps on $E$. Each attaching circle $L_i$ is nullhomologous in $M_J$ (since $\lk_Y(J,L_i) = 0$), so $H_1(M_J) \xrightarrow{\sim} H_1(E_0) \cong \Z\langle[\mu_J]\rangle$ and $H_2(E_0) \cong \Z[\widehat{F}] \oplus \Z^g$. Across the $2$-handles, compression changes $\widehat{F}$ by boundaries of $3$-balls $D^2 \times [-1/2,1/2] \subset \mathcal{H}_i^{(2)}$, so $[\Sigma] = [\widehat{F}] \in H_2(E_0)$. Attaching $\mathcal{H}^{(3)}$ along $\Sigma$ leaves $H_1$ unchanged and kills the primitive summand $\Z[\widehat{F}]$, giving $i_{J,*} \colon H_1(M_J) \xrightarrow{\sim} H_1(E) \cong \Z$, $H_2(E) \cong \Z^g$, and $i_{J,*} \colon H_2(M_J) \xrightarrow{0} H_2(E)$. For clarity, $H_3(E_0)\cong H_3(M_J)\cong\Z$ since only $2$-handles have been added. The relative generator in $H_3(E,E_0)$ maps injectively to $[\Sigma]$ in $H_2(E_0)$, so $H_3(E_0)\to H_3(E)$ is an isomorphism as well.

Next consider $i_{L,*} \colon H_*(M_L) \to H_*(E)$. In the intermediate boundary $M_{J \cup L}$, $H_1(M_{J \cup L}) \cong \Z^{g+1}$ is freely generated by the meridians $[\mu_J], [\mu_{L_1}],\dots,[\mu_{L_g}]$. A small meridian $\mu_J$ near $\partial F$ meets $\Sigma$ once ($\mu_J \cdot \Sigma = \pm 1$), whereas a small meridian $\mu_{L_i}$ around $L_i \subset \inter(F)$ pierces $F$ once on each side of $L_i$ with opposite signs, so $\mu_{L_i} \cdot \Sigma = 0$. Letting $N = M_{J \cup L} \setminus \inter\nu(\Sigma)$, Mayer--Vietoris on $M_L = N \cup (D^3 \sqcup D^3)$ and $M_{J \cup L} = N \cup (S^2 \times [-1,1])$ gives
\[
  H_1(M_L) \xleftarrow{\;\sim\;} H_1(N) \xrightarrow{\;\sim\;} \ker\bigl(\cdot[\Sigma] \colon H_1(M_{J \cup L}) \to \Z\bigr) = \bigoplus_{i=1}^g \Z[\mu_{L_i}].
\]
In $E_0$, each $\mu_{L_i}$ is the belt circle of $\mathcal{H}_i^{(2)}$ and bounds its cocore $2$-disk, so $[\mu_{L_i}] = 0 \in H_1(E_0)$. Hence $i_{L,*} \colon H_1(M_L;\Z) \to H_1(E;\Z)$ is the \emph{zero map}. Here the final boundary classes are compared through $N$ and the trace collar. No choice of disks for these classes in the final boundary is required.

From the exact sequence of $(E, M_J)$, we have $H_1(E,M_J) = 0$ and $H_2(E) \xrightarrow{\sim} H_2(E,M_J) \cong \Z^g$. By Poincar\'e--Lefschetz duality for $(E; M_J, M_L)$ and universal coefficients, $H_3(E,M_L) \cong H^1(E,M_J) = 0$ and $H_2(E,M_L) \cong H^2(E,M_J) \cong \Z^g$. In the exact sequence of $(E,M_L)$,
\[
  0 = H_3(E,M_L) \longrightarrow H_2(M_L) \xrightarrow{i_{L,*}} H_2(E) \longrightarrow H_2(E,M_L) \xrightarrow{\;\partial\;} H_1(M_L) \xrightarrow{\;0\;} H_1(E),
\]
$\partial \colon H_2(E,M_L) \to H_1(M_L)$ is a surjection between free abelian groups of equal rank~$g$, hence an isomorphism, so $i_{L,*} \colon H_2(M_L;\Z) \xrightarrow{\sim} H_2(E;\Z)$ is an isomorphism.

Applying Mayer--Vietoris to $W_J = E \cup_{M_L} W_L$ now yields two conclusions. First, since $H_1(M_L) \to H_1(E) \oplus H_1(W_L)$ takes the form $(0, \cong)$, we obtain $H_1(M_J) \xrightarrow{\sim} H_1(E) \xrightarrow{\sim} H_1(W_J) \cong \Z$, while $H_1(W_L) \to H_1(W_J)$ vanishes; consequently, $\pi_1(W_L) \to \pi_1(W_J)$ has trivial abelianization and maps into $\pi_1(W_J)^{(1)}$. Second, since $H_2(M_L) \to H_2(E) \oplus H_2(W_L)$ has an isomorphism in its first component and $(0,\cong)$ is injective on $H_1(M_L)$, the inclusion $W_L \hookrightarrow W_J$ induces an isomorphism $H_2(W_L;\Z) \xrightarrow{\sim} H_2(W_J;\Z)$. Thus the embedded hyperbolic basis surfaces of $W_L$ form a hyperbolic basis of $H_2(W_J;\Z)$ whose fundamental groups map into $\pi_1(W_J)^{(1)}$, making $W_J$ a smooth (respectively topological) $1$-solution for $J$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.94, every node/.style={font=\footnotesize}]
  \foreach \x/\lbl in {-6.2/$M_K$, -3.2/$M_{K_2}$, -0.2/$M_{K_3}$, 3.3/$M_{L_3}$} {
    \draw[very thick] (\x,-0.78) -- (\x,0.78);
    \node[above, font=\small] at (\x,0.82) {\lbl};
  }
  \draw[thick] (-6.2,0.68) -- (-3.2,0.68);
  \draw[thick] (-6.2,-0.68) -- (-3.2,-0.68);
  \node[font=\small] at (-4.70,0.22) {$-Z_1$};
  \node at (-4.70,-0.26) {band conc.\ ($S^3$)};

  \draw[thick] (-3.2,0.68) -- (-0.2,0.68);
  \draw[thick] (-3.2,-0.68) -- (-0.2,-0.68);
  \node[font=\small] at (-1.70,0.22) {$-Z_2$};
  \node at (-1.70,-0.26) {paired infections};

  \draw[thick] (-0.2,0.68) -- (3.3,0.68);
  \draw[thick] (-0.2,-0.68) -- (3.3,-0.68);
  \node[font=\small] at (1.55,0.22) {$E$};
  \node at (1.55,-0.26) {$2$-handles + $3$-handle};

  \draw[thick] (3.3,0.68) .. controls (7.05,0.68) and (7.05,-0.68) .. (3.3,-0.68);
  \node[font=\small] at (4.65,0.22) {$W_{L_3}$};
  \node at (4.65,-0.26) {spin $0$-solution};

  \draw[thin] (-6.15,-0.92) -- (-6.15,-1.05) -- (-0.25,-1.05) -- (-0.25,-0.92);
  \draw[thin] (-0.12,-0.92) -- (-0.12,-1.74) -- (5.95,-1.74) -- (5.95,-0.92);
  \node[fill=white, inner sep=1.5pt] at (-3.55,-1.34) {$H_*(M_K) \xrightarrow{\;\sim\;} H_*(-Z_1 \cup -Z_2) \xleftarrow{\;\sim\;} H_*(M_{K_3})$};
  \node at (2.92,-2.02) {$H_1(M_{L_3}) \xrightarrow{\;0\;} H_1(E), \qquad H_2(W_{L_3}) \xrightarrow{\;\sim\;} H_2(W_K)$};
\end{tikzpicture}
\caption{Assembly of the smooth $1$-solution $W_K = (-Z_1) \cup (-Z_2) \cup E \cup W_{L_3}$ for an algebraically slice knot $K \subset S^3$ in the proof of Theorem~\ref{thm:main}.}\label{fig:cobordism}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We prove $(d) \Rightarrow (b) \Rightarrow (c) \Rightarrow (a) \Rightarrow (d)$.

\smallskip
\noindent\emph{(d) $\Rightarrow$ (b).} If $K \subset S^3$ is smoothly homology concordant to $J \subset Y$ and $J$ has a smoothly $0$-solvable derivative, then $J$ is smoothly $1$-solvable by Lemma~\ref{lem:deriv-to-knot}, and hence $K$ is smoothly $1$-solvable by Lemma~\ref{lem:hom-conc}.

\smallskip
\noindent\emph{(b) $\Rightarrow$ (c) $\Rightarrow$ (a).} Every smooth $1$-solution is in particular a topological $1$-solution, and by Remark~\ref{rem:cot-compare} every topological $1$-solution in the sense of Definition~\ref{def:solvable} is a topological $1$-solution (and hence a topological $0.5$-solution) in the sense of \cite[Definition~1.2]{COT}. By \cite[Remark~1.3(2)]{COT}, every knot in $S^3$ that is topologically $0.5$-solvable is algebraically slice.

\smallskip
\noindent\emph{(a) $\Rightarrow$ (d).} Let $K \subset S^3$ be algebraically slice, and choose a Seifert surface $F \subset S^3$ of genus $g \ge 0$ with a derivative $L$ on $F$. If $g = 0$, then $K$ bounds the embedded disk $F \subset S^3$ and has the empty derivative $L = \emptyset$, which is smoothly $0$-solvable in $S^3 = \partial B^4$ by Proposition~\ref{prop:zero}, establishing~(d) with $(Y,J) = (S^3,K)$.

Assume now that $g \ge 1$, and let $\alpha = (\alpha_1,\dots,\alpha_g)$ be dual curves on $F$ with linking matrix $T \in M_g(\Z)$. Apply Corollary~\ref{cor:two-step} to $(V,T) = (\Z^g,T)$ to obtain $V \subseteq W_1 \subseteq W_2$ of ranks $g \le g_1 \le g_2$ ($h_1 = g_1 - g$, $h_2 = g_2 - g_1$) and the block upper-triangular matrix $S_2$ of Corollary~\ref{cor:two-step}(iii). By Proposition~\ref{prop:bands} and Lemma~\ref{lem:two-batches}, adding $h = h_1 + h_2$ bands in two batches produces a knot $K_2 \subset S^3$ smoothly ribbon concordant to $K$, with a genus-$g_2$ Seifert surface $F_2$, derivative $L_2 = L \cup c_1 \cup \dots \cup c_{h_1+h_2}$, and dual curves $\alpha' = (\alpha_1,\dots,\alpha_{g_2})$ realizing $S_2$, such that the protected disks $\Delta'_{h_1+1},\dots,\Delta'_{h_1+h_2}$ bounded by the second-batch circles are disjoint from $L$, from $\alpha_1,\dots,\alpha_{g_1}$, and from the first-batch bands. Second-batch bands may meet those disks, as allowed in Lemma~\ref{lem:two-batches}.

\emph{Step 1: Killing triple linking numbers.} Because $c_1,\dots,c_{h_1+h_2}$ bound pairwise disjoint disks away from $L$, $\TL(L_2) = \TL(L) \in \Lambda^3 \Z^g$. By Corollary~\ref{cor:two-step}(i), there exists
\[
  \xi = \sum_{1 \le i < j < k \le g_1} \xi_{ijk}\, e_i \wedge e_j \wedge e_k \in \Lambda^3 W_1
\]
such that $D_3(S_2)(\xi) = D_3(S_1)(\xi) = \TL(L_2)$. By Lemma~\ref{lem:two-batches}(ii), for each triple $1 \le i < j < k \le g_1$ we choose the connecting arcs of the wedge $W_{ijk} \subset \inter(F_2)$ formed by $\alpha_i,\alpha_j,\alpha_k$ inside the connected subsurface $F'_1$ completely disjoint from the second-batch disks $\Delta'_{h_1+1},\dots,\Delta'_{h_1+h_2}$. Applying Proposition~\ref{prop:infect}(i) successively to these triples with $m = -\xi_{ijk}$ yields a knot $K_{2.5} \subset Y_{2.5}$ smoothly homology concordant to $K_2$ with derivative $L_{2.5}$ and matrix $S_2$ satisfying $\TL(L_{2.5}) = 0$. At each of the finitely many steps the compact planar neighborhood is away from all protected disks. Its bicollar can be chosen inside the remaining collar of the surface and away from these disks, with a thinner collar left unchanged for the next step. The disks and their boundary framings therefore persist.

\emph{Step 2: Killing Sato--Levine invariants.} The triple-linking infections modified the ambient $3$-manifold only inside small neighborhoods of the push-offs $W_{ijk}^\pm$, all of which were disjoint from $\Delta'_{h_1+1},\dots,\Delta'_{h_1+h_2}$. Every second-batch component $c_s$ ($h_1 < s \le h_1 + h_2$) therefore \emph{still} bounds the embedded disk $\Delta'_s$ in $Y_{2.5}$ disjointly from every other component of $L_{2.5}$. Consequently, every two-component sublink of $L_{2.5}$ involving a second-batch component has a component bounding a disk in the complement of its partner and hence has vanishing Sato--Levine invariant, which means $\SL(L_{2.5}) \in \Lambda^2(W_1 \otimes \Z/2)$. By Corollary~\ref{cor:two-step}(ii), there exists $\zeta = \sum_{1 \le i < j \le g_2} \zeta_{ij}\, \bar{e}_i \wedge \bar{e}_j \in \Lambda^2(W_2 \otimes \Z/2)$ such that $D_2(S_2)(\zeta) = \SL(L_{2.5})$. Applying Proposition~\ref{prop:infect}(ii) to each pair $1 \le i < j \le g_2$ with $\zeta_{ij} = 1$ yields a smoothly homology-concordant knot with $\TL = 0$ and $\SL = 0$.

\emph{Step 3: Killing Arf invariants.} One application of Proposition~\ref{prop:infect}(iii) produces a knot $K_3$ in an integral homology $3$-sphere $Y$, smoothly homology concordant to $K_2$ (and hence to $K \subset S^3$), with a derivative $L_3$ satisfying $\TL(L_3) = 0$, $\SL(L_3) = 0$, and $\Arf((L_3)_r) = 0$ for all $1 \le r \le g_2$. Gluing $B^4$ along $S^3 = \partial B^4$ to the composite homology cobordism from $S^3$ to $Y$ furnishes a smooth compact integral homology $4$-ball $V$ with $\partial V = Y$. By Proposition~\ref{prop:zero}, $L_3 \subset Y$ is smoothly $0$-solvable (Figure~\ref{fig:cobordism}). This proves~(d).

Finally, $\F_1^{\mathrm{sm}} \subseteq \F_{0.5}^{\mathrm{sm}} \subseteq \{\text{algebraically slice}\}$ and $\F_1^{\mathrm{top}} \subseteq \F_{0.5}^{\mathrm{top}} \subseteq \{\text{algebraically slice}\}$, so (a) $\Leftrightarrow$ (b) $\Leftrightarrow$ (c) gives $\F_{0.5}^{\mathrm{sm}} = \F_1^{\mathrm{sm}}$ and $\F_{0.5}^{\mathrm{top}} \subseteq \F_1^{\mathrm{top}}$.
\end{proof}

\section{Obstructions across all surfaces and an explicit counterexample}\label{sec:example}

\begin{proof}[Proof of Corollary~\ref{cor:conj}]
Let $\mathcal{S}$ be the family of algebraically slice knots $K \subset S^3$ defined by Park and Powell \cite[Definition~6.13]{PP} by the property that $\psi(K,P) \neq 0$ for every Lagrangian subspace $P$ of the rational Alexander module of $K$. Suppose $K \in \mathcal{S}$ had a derivative $L = L_1 \cup \dots \cup L_g$ on some Seifert surface $F \subset S^3$ admitting a topological $0$-solution $W_L$. Because $H_1(M_L;\Z) \xrightarrow{\sim} H_1(W_L;\Z) \cong \Z^g$ is an isomorphism and $T^g = K(\Z^g,1)$ is aspherical, the meridian map $f \colon M_L \to T^g$ extends continuously over $W_L$, forcing $f_*([M_L]) = 0 \in H_3(T^g;\Z) \cong \Lambda^3 \Z^g$. Evaluating the $3$-dimensional coordinate cup products on $M_L$ gives $\bar{\mu}_L(ijk) = 0$ for all $1 \le i < j < k \le g$. Indeed, the capped Seifert surfaces are dual to those coordinates, with all triple intersections away from the caps.

We explain why a Lagrangian is available even on a stabilized surface. Write $R=\Q[t,t^{-1}]$ and order a symplectic system as $(\alpha,L)$. In the Alexander-dual generators the rational Alexander module is presented by
\[
 tA-A^\mathsf{T},\qquad A=\begin{pmatrix}D&X\\X^\mathsf{T}-I&0\end{pmatrix},
 \qquad X_{ij}=\lk(\alpha_i,L_j^+).
\]
Here $A$ is the positive push-off matrix. See \cite[Theorem~1.4]{FP} and \cite[Section~2.2]{PP}. Reversing the deck generator replaces $t$ with $t^{-1}$ throughout. The upper generators give a submodule $P$ presented by $U=I+(t-1)X$, since the other off-diagonal block $-tU(t^{-1})^\mathsf{T}$ is injective over $R$ (its determinant is a unit at $t=1$). The latter block presents the quotient. Their determinants have equal breadth, so $P$ has half the rational dimension. The upper left block of $(A-tA^\mathsf{T})^{-1}$ is zero over $\Q(t)$. Thus the Blanchfield formula of \cite[Theorem~1.4]{FP} gives isotropy, hence self-annihilation by nonsingularity.

On $P$ the matrix $X$ is well defined since it commutes with $U$, and $(1-t)X=I$. In particular $X$ preserves the finite-dimensional rational span of the upper generators and is invertible there. That span is therefore stable under $t=1-X^{-1}$ and also under $t^{-1}$ by injectivity. It is all of $P$. The positive lifts of the $L_j$ are precisely the columns of $X$ in these generators, so the metabolizer represents $P$ in the sense of \cite[Definition~2.2]{PP}. This proves the direction needed here without a degree assumption.

Now \cite[Theorem~4.4]{PP} gives $\psi(K,P)=0$, a contradiction. Equivalently, the zero class in $H_3(T^g)$ still vanishes after projection to the free abelian image used there. This is the all-surfaces obstruction of \cite[Theorem~C and Proposition~6.14(2)]{PP}. The full-degree formula of their Theorem~4.3 is unnecessary here.

By \cite[Proposition~6.14(1),(4)]{PP}, $\mathcal S$ contains representatives of infinitely many topological concordance classes, as well as a knot outside $\F_{1.5}^{\mathrm{top}}$. The concordance and filtration obstructions there use the locally flat category (see \cite[Sections~2.1 and 2.4]{PP} and \cite[Corollaries~5.9 and 10.2]{CHL10}). In the parameter check for part~(1), writing $a=2^n$ for $n\ge1$ and taking $(a+1,a^2+1,a^4+1)$, the four absolute differences after localization are
\[
 a^6+a^5+a^4+a^3+a^2+a+1,\quad a^3+a^2+a-1,\quad
 a^4-a^3+a+1,\quad a^5-a^4-a^2-1 .
\]
Indeed the three odd parameters are pairwise coprime, so none of their prime factors divides a difference. The removed powers of two are $1,a^3,a^2,a$, respectively, by expansion of the products in \cite[Example~6.4]{PP}. All four values exceed one. This calculation uses $-a^3$ in the third expression. The concordance separation itself is the additional signature argument of Proposition~6.14, independent of the finite calculation. Include the exceptional representative when choosing one knot from each of infinitely many classes. Every chosen knot is smoothly $1$-solvable by Theorem~\ref{thm:main}.
\end{proof}

We now examine one explicit member of $\mathcal{S}$ in complete detail and give a short direct proof of its smooth $1$-solvability bypassing Section~\ref{sec:lattice}. Let $K = K_{(3,5,17)} \subset S^3$ be the genus-three algebraically slice knot constructed in \cite[Example~6.4 and Figure~2]{PP} with parameters $(p_1,p_2,p_3) = (3,5,17)$ and all eight double-Borromean insertions. On the displayed surface take $L_i=J_i$ and $\alpha_i=\delta_i$ in their notation, with the indicated pairings. The coordinate derivative $L$ has $\bar{\mu}_L(123)=\pm1$. In order $(\alpha,L)$, the positive push-off matrix is $V_S=\left(\begin{smallmatrix}0&T\\T-I_3&0\end{smallmatrix}\right)$ with $T=\diag(3,5,17)$. In order $(L,\alpha)$ its upper right block is $T-I_3$. Thus the negative push-off matrix of Definition~\ref{def:derivative} is $T$, as required.

\begin{lemma}[Rational Lagrangians for $K_{(3,5,17)}$]\label{lem:lagrangians}
Let $S \colon \Q^6 \times \Q^6 \to \Q$ be the bilinear pairing with matrix $V_S = \left(\begin{smallmatrix} 0 & \diag(3,5,17) \\ \diag(2,4,16) & 0 \end{smallmatrix}\right)$ and skew part $H = S - S^\mathsf{T}$. A subspace $P \subseteq \Q^6$ satisfies $S|_{P \times P} = 0$ and $P = \{u \in \Q^6 : H(u,v) = 0 \text{ for all } v \in P\}$ if and only if $P$ is one of the eight $3$-dimensional coordinate planes selecting either the $i$-th or the $(i+3)$-th basis vector for each $i \in \{1,2,3\}$. The eight corresponding differences $\delta = \prod_{i=1}^3 y_i - \prod_{i=1}^3 \bar{y}_i$ for $(y_i,\bar{y}_i) \in \{(p_i,p_i-1),(p_i-1,p_i)\}$ are $\pm 127$, $\pm 104$, $\pm 44$, and $\pm 22$ (equivalently, $\prod_{i=1}^3 x_i - \prod_{i=1}^3 (x_i - 1)$ for $x_i \in \{p_i, 1 - p_i\}$ takes the values $127, -104, -44, 22$, each twice); after removing all prime factors in $\{2,3,5,17\}$, their absolute values are $127, 13, 11, 11$ (each occurring twice). In particular, none divides any power of $2\cdot 3\cdot 5\cdot 17$, and $K_{(3,5,17)} \in \mathcal{S}$.
\end{lemma}

\begin{proof}
Each of the eight coordinate planes manifestly satisfies $S|_{P \times P} = 0$ and equals its $H$-annihilator by nondegeneracy of $H$ on each pair $(e_i, e_{i+3})$. Conversely, let $P$ satisfy both hypotheses, and define $A = \diag(3,5,17,-2,-4,-16)$ on $\Q^6$. Direct expansion checks that for all $u, v \in \Q^6$ and $r \in \Q$,
\[
  H\bigl((A - r I_6)u, v\bigr) = (1 - r)S(u,v) + r S(v,u),
\]
which vanishes whenever $u, v \in P$; hence $(A - r I_6)P \subseteq P$ for every $r \in \Q$. Because the six diagonal entries $3, 5, 17, -2, -4, -16$ of $A$ are pairwise distinct, applying the product of five factors $(A - r I_6)$ omitting one eigenvalue gives a nonzero scalar multiple of the corresponding coordinate projection, which therefore preserves $P$. Pairing the isolated $i$-th and $(i+3)$-th projections via $S|_{P \times P} = 0$ forces either the $i$-th or the $(i+3)$-th coordinate to vanish identically on $P$ for each $i \in \{1,2,3\}$, so $P$ is contained in, and by $P = P^{\perp_H}$ equal to, one of the eight coordinate planes. Direct arithmetic gives
\begin{gather*}
  3\cdot 5\cdot 17 - 2\cdot 4\cdot 16 = 127, \qquad 3\cdot 5\cdot 16 - 2\cdot 4\cdot 17 = 104 = 2^3 \cdot 13, \\
  3\cdot 4\cdot 17 - 2\cdot 5\cdot 16 = 44 = 2^2 \cdot 11, \qquad 2\cdot 5\cdot 17 - 3\cdot 4\cdot 16 = -22 = -2 \cdot 11
\end{gather*}
(with opposite signs for the four complementary planes). As $V_S$ is nonsingular, the Alexander polynomial has degree six, and a lift of the surface induces a rational isomorphism to the Alexander module (the presentation expresses $t$ by an invertible rational matrix). Each rational Blanchfield Lagrangian has a representing metabolizer by \cite[Lemma~2.3]{PP}. Conversely the preceding proof takes each coordinate metabolizer to a Lagrangian, and the isomorphism distinguishes them. Each choice takes one line per reciprocal pair, never both. In the diagram of \cite[Example~6.4]{PP} the eight coordinate derivatives all have triple number of absolute value one.

For the order computation interchange the two curves in each switched pair, negating the new dual so the upper entry becomes $x_i=1-p_i$ instead of $x_i=p_i$. Let $\widetilde P$ be the preimage of the rational Lagrangian in the integral Alexander module $\mathcal A(K)$. As in \cite[proof of Corollary~5.3]{PP}, in their deck convention
\[
 B'=\mathcal A(K)/\widetilde P
   \cong\bigoplus_{i=1}^3\Z[1/(x_i(x_i-1))],
 \qquad t_i=(x_i-1)/x_i.
\]
Indeed the quotient has three scalar relations $x_i t-(x_i-1)$ (invert $t$ in the preceding presentation). Both denominators are units since $1-t$ and $t^{-1}-1$ give their inverses. The summands are torsion-free over $\Z$, hence already the quotient by the saturated kernel. The three band meridians map to the coordinate units. By passage to the directed union of finite free lattices, $H_3(B';\Z)=\Lambda^3 B'=\Z[1/(2\cdot3\cdot5\cdot17)]$ and the exterior product of those units is a generator over this localization. By \cite[Theorem~4.3]{PP} its image up to sign is $\psi$. The circle-extension sequence there gives kernel $(t_*-1)H_3(B')$, with $t_*$ acting by $\prod_i t_i$. Thus the order of the image is the absolute product difference after removing the inverted primes. This gives $127,13,11,11$, each twice, proving membership in $\mathcal S$. No assertion about the entire third homology of the extension is needed.
\end{proof}

\begin{proposition}[Direct three-band proof for $K_{(3,5,17)}$]\label{prop:explicit}
Set $T = \diag(3,5,17)$ and define the $3 \times 3$ and $6 \times 6$ integral matrices
\[
  C = \begin{pmatrix} 2 & -1 & -3 \\ 1 & -3 & -1 \\ 2 & 1 & 2 \end{pmatrix}, \qquad
  B = T + 127\,C = \begin{pmatrix} 257 & -127 & -381 \\ 127 & -376 & -127 \\ 254 & 127 & 271 \end{pmatrix}, \qquad
  T' = \begin{pmatrix} T & C \\ 0 & B \end{pmatrix}.
\]
Then $v = e_1 \wedge e_2 \wedge e_3 \in \Lambda^3 \Z^6$ lies in $D_3(T')(\Lambda^3 \Z^6)$, and $D_2(T')$ is invertible modulo~$2$ on $\Lambda^2(\Z/2)^6$. Consequently, $K_{(3,5,17)}$ is smoothly $1$-solvable without invoking Section~\ref{sec:lattice}.
\end{proposition}

\begin{proof}
Define the graph embedding $G \colon \Z^3 \to \Z^6$ by $G(x) = (x, 127x)$, so $G e_i = e_i + 127 e_{i+3}$ for $i = 1, 2, 3$. Because the upper and lower blocks of $T' G(x)$ are $Tx + 127 Cx = Bx$ and $127 Bx$, we have the intertwining identity $T' G = G B$, and likewise $(T' - I_6)G = G(B - I_3)$. Direct cofactor expansion gives
\[
  \det B = \det(B - I_3) = -56{,}106{,}567.
\]
Hence $w = G e_1 \wedge G e_2 \wedge G e_3 \in \Lambda^3 \Z^6$ satisfies $D_3(T')(w) = \bigl(\det B - \det(B - I_3)\bigr)w = 0$. On the other hand, $D_3(T')(v) = (3\cdot 5\cdot 17 - 2\cdot 4\cdot 16)v = 127 v$, and expanding $w$ modulo~$127$ shows that
\begin{align*}
  u = \frac{v - w}{127}
  &= -\bigl(e_1 \wedge e_2 \wedge e_6 - e_1 \wedge e_3 \wedge e_5 + e_2 \wedge e_3 \wedge e_4\bigr) \\
  &\quad - 127\bigl(e_1 \wedge e_5 \wedge e_6 - e_2 \wedge e_4 \wedge e_6 + e_3 \wedge e_4 \wedge e_5\bigr)
  - 16{,}129\, e_4 \wedge e_5 \wedge e_6
\end{align*}
lies in $\Lambda^3 \Z^6$ and satisfies $D_3(T')(u) = \bigl(D_3(T')(v) - D_3(T')(w)\bigr)/127 = v$.

Modulo~$2$, $T \equiv I_3$ and $B \equiv \left(\begin{smallmatrix} 1 & 1 & 1 \\ 1 & 0 & 1 \\ 0 & 1 & 1 \end{smallmatrix}\right)$, whose characteristic polynomial over $\mathbb{F}_2$ is $s^3 + s + 1$, which is irreducible over $\mathbb{F}_2$. Over $\mathbb{F}_8 = \mathbb{F}_2[s]/(s^3 + s + 1)$, $T'$ triangularizes with diagonal entries $1, 1, 1, \lambda_1, \lambda_2, \lambda_3$ ($\lambda_i \in \mathbb{F}_8 \setminus \mathbb{F}_2$, $\lambda_1 + \lambda_2 + \lambda_3 = 0$), so $D_2(T') \bmod 2$ triangularizes on $\Lambda^2 \mathbb{F}_8^6$ with the $15$ diagonal entries $\mu + \nu + 1$ for distinct index pairs: two eigenvalues of $T$ give $1 + 1 + 1 = 1 \neq 0$; one of $T$ and one of $B$ give $1 + \lambda_i + 1 = \lambda_i \neq 0$; and two of $B$ give $\lambda_i + \lambda_j + 1 = \lambda_k + 1 \neq 0$. Thus $\det D_2(T') \equiv 1 \pmod{2}$ and $D_2(T')$ is invertible modulo~$2$.

By Proposition~\ref{prop:bands} with $h = 3$, $K_{(3,5,17)}$ is smoothly ribbon concordant to a knot $K' \subset S^3$ with a genus-six derivative $L'$ of matrix $T'$ and $\TL(L') = \pm v \in \im D_3(T')$. In the notation of \cite[Theorem~6.6]{DMOP}, $A=T'-I$ and $B^\mathsf T=T'$ for the two off-diagonal blocks, so their differences are $-D_k(T')$ with the same images. Use Proposition~\ref{prop:infect}(i) with the signed preimage above to kill $\TL$, then (ii) using surjectivity of $D_2(T')$ modulo two on the entire exterior square, then (iii). Cap the resulting homology cobordism at $S^3$ by a ball. Proposition~\ref{prop:zero} and Lemmas~\ref{lem:deriv-to-knot} and~\ref{lem:hom-conc} give the result. This proof needs no second batch.
\end{proof}

\begin{remark}[Two-band identity for consecutive diagonal entries]\label{rem:quadratic-block}
When two diagonal entries of $T = \diag(x,y,z)$ satisfy $y - x = \pm 1$---such as $(p_1,p_2,p_3) = (2,3,11)$ as a specialization of \cite[Example~6.4]{PP}, where $2\cdot 3\cdot 11 - 1\cdot 2\cdot 10 = 46$---only two extra coordinates are needed to hit $e_1 \wedge e_2 \wedge e_3$. Indeed, in any commutative ring $R$, putting $n = xyz - (x-1)(y-1)(z-1)$ and defining the $4 \times 4$ matrices
\[
  T_4 = \begin{pmatrix} x & 0 & 0 & 1 \\ 0 & y & 0 & 1 \\ 0 & 0 & x & n \\ 0 & 0 & 1 & y \end{pmatrix}, \qquad
  U = \begin{pmatrix} 0 & 0 & 0 & -1 \\ 0 & 0 & y-x & -1 \\ 0 & x-y & 0 & -n \\ 1 & 1 & n & 0 \end{pmatrix}, \qquad
  E_{12} = \begin{pmatrix} 0 & 1 & 0 & 0 \\ -1 & 0 & 0 & 0 \\ 0 & 0 & 0 & 0 \\ 0 & 0 & 0 & 0 \end{pmatrix},
\]
direct expansion gives $z\, T_4 U T_4^\mathsf{T} - (z-1)(T_4 - I_4)U(T_4 - I_4)^\mathsf{T} = (y - x)E_{12}$. Identifying $U$ with $-e_1 \wedge e_4 + (y-x)e_2 \wedge e_3 - e_2 \wedge e_4 - n\, e_3 \wedge e_4$ and appending a fifth coordinate $e_5$ on which $S_5 = \diag(T_4, z)$ acts by $z$ yields $D_3(S_5)(U \wedge e_5) = (y - x)\,e_1 \wedge e_2 \wedge e_5$.
\end{remark}

\begin{remark}[Consistency with Park and Powell's obstruction]\label{rem:consistency}
For a $1$-solution $W$ let $P$ be its rational kernel and $T_W$ the integer torsion of $\mathcal A(W)$. If $\mathcal A(K)\to\mathcal A(W)/T_W$ is onto, it induces an isomorphism $\mathcal A(K)/\widetilde P\cong\mathcal A(W)/T_W$ by the definition of rational kernel. Use the meridian splitting of the metabelian quotient of $\pi_1(W)$ and then this isomorphism. The map of \cite[Definition~3.6]{PP} extends over $W$, so the boundary fundamental class maps to zero, giving $\psi(K,P)=0$ (the argument of \cite[proof of Theorem~3.8 and Remark~3.9]{PP}). Thus for $K\in\mathcal S$ this surjectivity fails for every $1$-solution. A surjection on fundamental groups would imply it by passing to commutators and abelianizing. No rational rank increase or attribution to a particular band follows.
\end{remark}

\begin{remark}[Open questions]\label{rem:open}
This argument leaves open the comparison $\F_{n.5}=\F_{n+1}$ for positive integers $n$ and Conjecture~\ref{conj:pp} for positive half-integral levels, including integers. For string links, Otto \cite[Theorem~5.1]{Ott} finds an infinite cyclic subgroup in the corresponding quotient for $m\ge 3\cdot 2^{n+1}$ components, hence for $m\ge6$ at $n=0$.
\end{remark}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}